\documentclass[11pt]{amsart}
\usepackage{ben}
\usepackage{amsmath,amsthm,amssymb,amsfonts}
\usepackage{mathrsfs,xfrac,nicefrac,faktor,esint,dsfont,mathtools}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{Tr}
\newcommand{\I}{\mathds{1}}
\newcommand{\tiltheta}{\widetilde{\theta}}
\title[2D Boussinesq finite-time blow-up]{On finite-time blow-up of the 2D inviscid Boussinesq equations}

\author{Xi Chen}
\address{Department of Mathematics and Computer Science, University of Basel, Spiegelgasse 1, CH-4051 Basel, Switzerland}
\email{xi01.chen@unibas.ch}

\author{Hedong Hou}
\address{Department of Mathematics, ETH Z\"urich, R\"amistrasse 101, 8092 Z\"urich, Switzerland}
\email{hedong.hou@math.ethz.ch}

\author{Haoling Xiang}
\address{Department of Mathematics, Huxley Building, South Kensington Campus, Imperial College London, London SW7 2AZ, United Kingdom}
\email{h.xiang23@imperial.ac.uk}

\date{November 20, 2026}
\subjclass[2020]{35Q35, 76B03, 35B44, 76B70}
\keywords{Boussinesq equations, finite-time blow-up, Kelvin waves, inclined shear}

\begin{document}

\begin{abstract}
We construct smooth odd periodic data for the 2D inviscid
Boussinesq equations whose temperature gradient becomes unbounded at
the origin in finite time. On an accelerating shear with inclination
$\delta$, a wave amplifies its temperature gradient by a factor of
at least $\exp(c/\sqrt\delta)$. At the first return of its vorticity
to zero, the gradient points downwards with inclination asymptotic to
$\delta/2$. We use the successive zeros of the leading wave vorticity to select
return times on successively shorter intervals. An upper bound on the pressure Hessian permits correction
of each periodic wave with both particle endpoints prescribed.
A transverse Green function bounds the contribution of late forcing
to the initial velocity by the inverse of the preceding amplification,
yielding smooth initial data for the limiting solution.
\end{abstract}

\maketitle

\section{Introduction}
Consider the inviscid Boussinesq equations
\begin{equation}\label{eq:mainpde}
    \tag{B}
    \begin{cases}
        \partial_t u + u \cdot \nabla u + \nabla p = \theta \bfe_2 \\
        \partial_t\theta+u\cdot\nabla\theta=0 \\
        \Div u=0 \\
        u(0) = u_0, \quad \Div u_0 = 0, \quad \theta(0) = \theta_0
    \end{cases}
\end{equation}
on the 2-dimensional torus $\bT^2=(\bR/2\pi\bZ)^2$. Here $u$ denotes the velocity, $\theta$ denotes the temperature, and $p$ denotes the pressure.
Write $\bfe_1:=(1,0)$ and $\bfe_2:=(0,1)$.
The temperature is constant on each particle path. Its gradient, however,
can grow as the flow brings distinct temperature layers together.
The odd symmetry is defined by central inversion, so
$u(t,-x)=-u(t,x)$ and $\theta(t,-x)=-\theta(t,x)$.
The equations preserve this symmetry, with the mean-zero pressure even.
In particular, $u(t,0)=0$, and the particle at the origin remains there.

\begin{theorem}\label{thm:main}
There are odd, mean-zero $C^\infty$ initial data $(u_0,\theta_0)$ on
$\bT^2$, with $\Div u_0=0$, whose unique smooth solution of
\eqref{eq:mainpde} has maximal lifespan $[0,T_*)$, $0<T_*<\infty$, and
\[
               \limsup_{t\uparrow T_*}|\nabla\theta(t,0)|=\infty .
\]
The origin is a stationary particle throughout this interval.
\end{theorem}

Write $D_t=\partial_t+u\cdot\nabla$ and
$\omega=\partial_1u_2-\partial_2u_1$. Taking the curl of the momentum
equation and differentiating the transport equation gives
\[
       D_t\omega=\partial_1\theta,\qquad
       D_t\nabla\theta=-(\nabla u)^T\nabla\theta .
\]
Section~\ref{sec:mechanism} shows how a shear turns the temperature
gradient and reverses the production of wave vorticity at the origin.

\subsection{Related work}
Pumir and Siggia~\cite{PS} and E and Shu~\cite{ES} studied the sharpening
of Boussinesq fronts numerically. C\'ordoba and Fefferman~\cite{CordFef}
excluded collapse of a regular front of positive length when the maximum
speed is time-integrable. Under symmetry and sign assumptions on the data,
Kiselev, Park and Yao~\cite[Theorems~1.3 and~1.4]{KPY} bounded
$\sup_{0\le s\le t}\|\nabla\theta(s)\|_\infty$ from below by
$ct^{1/2}$ on the torus and by $ct^2$ in a strip, throughout smooth
existence. Theorem~\ref{thm:main} follows the gradient at one particle.

Chae and Nam~\cite{ChaeNam} established local classical solvability for
the planar Cauchy problem. Chen and Hou~\cite{CH1,CH2} proved blow-up for
smooth finite-energy data in the half-plane. Elgindi and Jeong~\cite{EJ}
constructed finite-energy sector examples with Lipschitz data. In the
plane, Elgindi and Pasqualotto~\cite{EP,EPlin} obtained blow-up for
$C^{1,\alpha_*}$ data, for some $\alpha_*>0$, smooth away from the origin. Multiscale
constructions for forced fluids include~\cite{CMZEuler,CMZIPM}. For
Boussinesq, C\'ordoba, La\'in-Sanclemente and Mart\'inez-Zoroa~\cite{CLMZ}
constructed a forced cascade, and Alp\"oge and Buckmaster~\cite{AlBu}
proved blow-up with smooth forcing in both equations. Their
Lemma~3.1 gives the affine Boussinesq wave equations used below, and
their controlled rotation returns the wave vorticity to zero. Here
the accelerating inclined shear produces the return without a control
term.

The wave calculation uses the shear-wave cancellation of Craik and
Criminale~\cite{CC} and the short-wave equations of Lifschitz and
Hameiri~\cite{LH}. The endpoint formulation draws on the geometry of
incompressible flow~\cite{Arnold,EbinMarsden} and Brenier's least-action
principle~\cite{Brenier}. The Euler construction in~\cite{OpenAIEuler},
also presented in~\cite{ZhengEuler}, uses an upper pressure-Hessian bound
to control a two-endpoint problem. For incompressible porous media,
Dai~\cite{Dai} uses such an upper bound to control the preparation of a
new layer. Zheng~\cite{Zheng} combines inclined layers, one-sided profiles,
terminal displacement conditions for phase means, and correction of a finite
expansion. In the present endpoint problem the second-order transverse Green
function estimates how late forcing contributes to the initial velocity.

\subsection{Acknowledgments}
This project began during Xi Chen and Haoling Xiang's visit to Zurich from 27 September to 2 October 2026. They thank ETH Zurich for its hospitality. Hedong Hou was supported by Simons Initiative of Geometry of Flows.

\subsection{AI statement}
The authors proposed the underlying mechanism and used ChatGPT (6.1 Sol) to assist with the detailed computations.

\section{The mechanism and the proof of Theorem~\ref{thm:main}}\label{sec:mechanism}

At the stationary particle $x=0$ we follow the temperature gradient
$\nabla\theta$ and the velocity gradient $\nabla u$. Consider a layer
released from rest with $\nabla\theta=-G\nu$, where $G>0$ is the
magnitude of the gradient and $\nu$ is the upward unit normal to the
temperature level lines. Its horizontal component
$\delta:=\nu\cdot\bfe_1$ is small and positive. Thus
$\nu=(\delta,\sqrt{1-\delta^2})$ and $\delta$ is the sine of its angle
from the vertical. The temperature decreases upwards, so cold fluid lies
above warm fluid. Pressure balances the component of buoyancy normal
to the layers. The tangential component makes neighboring layers slide
past one another, creating a shear.

A weak wave enters this shear with a horizontal wave vector. Where the
wave carries warm fluid upwards, it reinforces the temperature perturbation
that drives the upward motion. At the same time the shear turns the wave
vector downwards. When its horizontal component changes sign, the
horizontal temperature gradient of the wave changes sign with it, reversing
the production of wave vorticity. The vorticity then decreases to zero.
At this \emph{return}, the wave's velocity gradient vanishes and its
temperature gradient points downwards. The shear has subtracted about
$2\nu/\delta$ from the initial unit wave vector. The spacing of the wave
fronts has therefore shrunk to about $\delta/2$ of its initial value,
and their new upward normal has horizontal component about $\delta/2$.
To first order in time this wave acts as a top-heavy layer released
from rest, with a larger temperature gradient and a smaller tilt.
Its shear turns the next wave. The velocity gradient left by the
older layers is small on the time scale of this new layer.

At fixed $G$, a smaller tilt weakens the shear and gives the wave more
time in the initial regime where its growth rate is comparable to
$\sqrt G$, the growth rate for horizontal layers. The temperature amplitude grows by a factor of at least
$e^{c/\sqrt\delta}$, so a small incident wave can leave a gradient much
larger than $G$. The return time is asymptotic to $2/(\delta\sqrt G)$.
In the iteration $G$ grows fast enough that the successive return
intervals have finite sum. The incident wavelength in the normalized
affine model is $2\pi/N$. On the torus the background varies across
a wavelength. A derivative falling on an older phase in place of the
new one brings a factor of order $R/N$, where $R$ is the frequency
scale of the preceding waves. All waves are already present
at time zero. We choose $N$ so that the incident amplitude absorbs
every fixed power of the frequency in the initial temperature. For
the initial velocity the corresponding smallness follows from an
estimate for the equation with prescribed particle endpoints.

\subsection{A wave on an inclined shear}
The unit tangent to the layers is $\nu^\perp:=(-\nu_2,\nu_1)$.
The affine shear has velocity gradient $-tG\delta\,\nu^\perp\otimes\nu$.
Superimpose a wave with an odd periodic profile of slope one at zero.
Let $k(t)$ be its wave vector normalized by $k(0)=\bfe_1$.
At the origin write $A(t)$ for its vorticity and $B(t)k(t)$ for its
temperature gradient. Set $\beta:=G(\nu\cdot\bfe_2)$ and introduce
the dimensionless time $\gamma(t):=\delta\sqrt\beta\,t$, where $t$
is the time since release. The shear gives
$k(t)=\bfe_1-\gamma(t)^2\nu/(2\delta)$, and the amplitudes satisfy
\[
 \frac{\rmd A}{\rmd t}=k_1B,\qquad
 \frac{\rmd B}{\rmd t}=\frac{\beta A}{|k|^2},\qquad
 A(0)=0,\quad B(0)=\epsilon>0 .
\]

\begin{prop}[One-wave gain and return]\label{prop:onewave}
For sufficiently small $\delta>0$, the first positive zero $t_\delta$
of $A$ is simple. At this return $B$ attains its unique maximum on $0\le \gamma\le3$,
and, for absolute constants $c,C>0$,
\begin{equation}\label{eq:mechanism-return}
 \gamma(t_\delta)=2+o(1),\qquad
 e^{c/\sqrt\delta}\le\frac{B(t_\delta)}{\epsilon}\le e^{C/\sqrt\delta},
 \qquad |k(t_\delta)|=\frac{2+o(1)}{\delta}.
\end{equation}
The new upward normal $\nu_+:=-k(t_\delta)/|k(t_\delta)|$ has inclination
$\delta_+:=\nu_+\cdot\bfe_1=(\tfrac12+o(1))\delta$ as $\delta\downarrow0$.
For any $G_+>0$, some $0<\epsilon\le C\delta G_+e^{-c/\sqrt\delta}$
gives the wave increments at $(t_\delta,0)$
\[
 \nabla\tiltheta=-G_+\nu_+,\qquad \nabla\tilu=0,\qquad
 \partial_t\nabla\tilu=-G_+\delta_+\,\nu_+^\perp\otimes\nu_+ .
\]
The wave's contribution to the pressure Hessian at the origin is
negative semidefinite up to and including the return.
\end{prop}

In these variables the torque $k_1B$ reverses at $\gamma=\sqrt2$,
and $A$ returns to zero at $\gamma=2+o(1)$. In the iteration $G>1$ and we choose
$G_+:=G^{11/10}$, so the old gradient is smaller
by a factor $G^{-1/10}$.

\subsection{The periodic induction step}
Set $t_0:=0$. For a large integer $m$, take
$\delta_0:=(1+m^2)^{-1/2}$ and
$\nu_0:=(\delta_0,\sqrt{1-\delta_0^2})$. Define the gradient magnitudes by
\begin{equation}\label{eq:gradients}
  G_0:=\exp\bigl((\log(1/\delta_0))^2\bigr),\qquad G_{j+1}:=G_j^{11/10}.
\end{equation}
For $j\ge1$, let $t_j$ denote the return of the leading amplitude
of wave $j$ on its parent. Write $-G_j\nu_j$ for its leading
temperature-gradient increment there and set $\delta_j:=\nu_j\cdot\bfe_1$.
The corresponding gradient of the exact periodic solution satisfies
\eqref{eq:periodic-gradients}.
The stage runs until the $j$th level stopping time
\[
 T_j:=t_j+\frac{3}{\delta_j\sqrt{G_j(\nu_j\cdot\bfe_2)}} .
\]
The next wave returns at $t_{j+1}<T_j$. Let $X_j(t,a)$ denote the
position at time $t$ of the particle starting at $a$. At the origin
the incoming wave obeys the same amplitude equations with
$k'=-(\nabla u_j)^Tk$, $\beta:=-\nabla\theta_j\cdot k^\perp$,
$A(0)=0$ and $B(0)>0$.
Its phase gives $|k(t_j)-\bfe_1|\le\delta_j^{10}$, with
$k(0)=\bfe_1$ for the first wave.

\begin{prop}[Periodic induction step]\label{prop:step}
For sufficiently small $\delta_0$, the construction starts on $[0,T_0]$
from a smooth odd periodic shear at rest at $t=0$ with central
temperature gradient $-G_0\nu_0$. Given a stage $j$ constructed on
$[0,T_j]$, one can add a localized wave and obtain a smooth odd
periodic solution $(u_{j+1},\theta_{j+1})$ of \eqref{eq:mainpde} on
that interval. Its return satisfies $t_j<t_{j+1}<T_{j+1}\le T_j$,
so the step can be repeated on $[0,T_{j+1}]$.

\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{item:stage-return} \emph{(Return and gain)}
On stage $j$, $t_{j+1}$ is the first zero of $A$ after
$t_j+G_j^{-1/2}$. It is simple, and $\nu_{j+1}:=-k(t_{j+1})/|k(t_{j+1})|$
points upwards. The return time and inclination satisfy
\begin{equation}\label{eq:periodic-return}
 \delta_j\sqrt{G_j(\nu_j\cdot\bfe_2)}\,(t_{j+1}-t_j)=2+o(1),
 \qquad \frac{\delta_{j+1}}{\delta_j}=\tfrac12+o(1).
\end{equation}
All bounds are uniform in $j$, and the errors tend to zero with $\delta_0$. The new wave satisfies
\[
 (Bk)(t_{j+1})=-G_{j+1}\nu_{j+1},\qquad
 \sup_{0\le t\le t_j+G_j^{-1/2}} |(Bk)(t)|
       \le CG_{j+1}e^{-c/\sqrt{\delta_j}} .
\]
For the exact periodic solution at this return,
\begin{equation}\label{eq:periodic-gradients}
 \nabla\theta_{j+1}(t_{j+1},0)=-G_{j+1}\nu_{j+1}+O(G_j),
 \qquad |\nabla u_{j+1}(t_{j+1},0)|\le C\sqrt{G_j}.
\end{equation}
\item\label{item:stage-earlier} \emph{(Effect on earlier times)}
For either field $f=u,\theta$, the gradients at equal particle labels
satisfy
\begin{equation}\label{eq:periodic-early}
 \sup_{\substack{0\le t\le t_j\\ a\in\bT^2}}
 |\nabla f_{j+1}(t,X_{j+1}(t,a))-\nabla f_j(t,X_j(t,a))|
 \le 2^{-j-1}.
\end{equation}
\item\label{item:stage-data} \emph{(Initial data)}
For every integer $r\ge0$, uniformly in $j$, the same stages satisfy
\[
 \|u_{j+1}(0)-u_j(0)\|_{C^r}
 +\|\theta_{j+1}(0)-\theta_j(0)\|_{C^r}\le C_r\,2^{-j}.
\]
\end{enumerate}
\end{prop}

Proposition~\ref{prop:onewave} gives the pressure sign at the origin.
On the torus an upper bound on the pressure Hessian permits a correction
with prescribed endpoints and initial temperature. The resulting initial
velocity satisfies part~\ref{item:stage-data}.

\begin{proof}[Proof of Theorem~\ref{thm:main} admitting Propositions~\ref{prop:onewave} and~\ref{prop:step}]
At the origin the periodic base shear has exactly the affine shear
gradient of Proposition~\ref{prop:onewave}. Apply that proposition
with $G=G_0$ and $G_+=G_1$ to choose the incident amplitude of the
first wave. At its return the wave adds gradient $-G_1\nu_1$ and zero
velocity gradient. Proposition~\ref{prop:step} realizes this wave on
the torus and repeats the construction on each resulting solution,
with the errors in \eqref{eq:periodic-gradients}.

Choose $\delta_0$ small enough that
$2/5\le\delta_{j+1}/\delta_j\le3/5$ for every $j$.
Since $\nu_j$ is upward and $\delta_j\le\delta_0$, we have
$\nu_j\cdot\bfe_2\ge1/2$. By
\eqref{eq:gradients} and \eqref{eq:periodic-return},
\[
 0<t_{j+1}-t_j\le C\delta_j^{-1}G_j^{-1/2}
       \le C\delta_0^{-1}(5/2)^j G_0^{-(11/10)^j/2}.
\]
The series converges, so $t_j\uparrow T_*$ for some $0<T_*<\infty$.

Fix $j$. Summing \eqref{eq:periodic-early} at a fixed label $a$ bounds
the difference of the gradients at stages $i\ge j$ and $j$ by
$\sum_{h=j}^{i-1}2^{-h-1}\le2^{-j}$ throughout $[0,t_j]$.
Since every $X_i(t,\cdot)$ is onto, the velocity and temperature
gradients are uniformly bounded there. Part~\ref{item:stage-data}
gives convergence of the initial data in every $C^r$.
For any smooth stage write $E_s=\|u\|_{H^s}^2+\|\theta\|_{H^s}^2$,
$s\ge3$ an integer. Differentiating \eqref{eq:mainpde} in space and
integrating by parts on the torus gives
\[
 E_s'\le C_s(1+\|\nabla u\|_\infty+\|\nabla\theta\|_\infty)E_s .
\]
Incompressibility cancels the pressure and the principal transport
term. Buoyancy contributes at most $E_s$. For $f=u,\theta$ and
$1\le k\le l\le s$, each commutator product satisfies
\[
 \big\|(\partial^k u)\,\nabla\partial^{l-k}f\big\|_2
 \le C_s\bigl(\|\nabla u\|_\infty\|f\|_{H^s}
            +\|\nabla f\|_\infty\|u\|_{H^s}\bigr).
\]
For $l>1$ interpolate the two factors with
Hölder exponents $2(l-1)/(k-1)$ and $2(l-1)/(l-k)$, taking $\infty$
at a zero denominator. For $l=1$ use Hölder directly.
Gronwall gives the uniform bound on $[0,t_j]$
\cite[Lemma~3.2]{ChengXu} (see also~\cite{KatoPonce}).
The projected equations bound one time derivative in $H^{s-1}$. Compact
Sobolev embedding and Arzelà--Ascoli give a diagonal subsequence
converging in $C([0,t_j];H^{s-1})$ for every $j,s$. Its limit solves
\eqref{eq:mainpde} smoothly on $[0,T_*)$ with the limiting data.
Testing the difference equations in $L^2$ gives the same differential
inequality for the squared difference norm with the gradients of the
second solution. Gronwall then gives uniqueness. Oddness gives mean-zero data.

All flows fix the origin, and the subsequence converges in $C^1$ at
each $t_j$. The sum of the errors at label zero and the lower bound
from \eqref{eq:periodic-gradients} therefore give
\[
 |\nabla\theta(t_j,0)|\ge G_j-CG_{j-1}-2^{-j}
       \longrightarrow\infty .
\]
Since the return times approach $T_*$, the maximal smooth lifespan
ends at $T_*$.
\end{proof}

\section{A wave on an inclined shear}
We prove Proposition~\ref{prop:onewave} and quantify the change
in the return time and gain when earlier waves perturb the shear.

For any vector $k=(k_1,k_2)$ write $k^\perp:=(-k_2,k_1)$
and, for $k\ne0$, $\widehat k:=k/|k|$. We use
$(\nabla u)_{ij}=\partial_j u_i$. The flow map $X(t,a)$ starts at $a$
and $F=\nabla_aX$ has determinant one. Along a trajectory a prime
denotes time differentiation. For symmetric matrices, $P\preceq Q$ means
that $Q-P$ is positive semidefinite, and
$\lambda_{\max}^+(P)=\max(0,\lambda_{\max}(P))$.
The constants in $\lesssim$ and $\sim$ are uniform in the stage and the
frequencies. They may depend on fixed regularity indices. A polynomial
bound in nonnegative $x_1,\ldots,x_m$ has the form $C(1+\sum_i x_i)^C$.
Torus averages are normalized and $\Delta^{-1}$ annihilates constants.

\subsection{The exact wave}
Let $\nu=(\delta,\sqrt{1-\delta^2})$. For any smooth odd profile
with $f'(0)=-G$, the fields
\begin{equation}\label{eq:shear}
 \theta=f(\nu\cdot x),\qquad u=t\delta\theta\nu^\perp,\qquad
 p=(\nu\cdot\bfe_2)\int_0^{\nu\cdot x}f(r)\,\rmd r
\end{equation}
solve \eqref{eq:mainpde} on $\bR^2$. Indeed $u$ is tangent to the
temperature layers, and the projection of $\theta\bfe_2$ onto $\nu$
is $\nabla p$. At the origin
\begin{equation}\label{eq:shear-origin}
 \nabla\theta=-G\nu,\qquad \nabla u=-tG\delta\,\nu^\perp\otimes\nu,
 \qquad \nabla^2p=-G(\nu\cdot\bfe_2)\,\nu\otimes\nu .
\end{equation}
We call $\delta=(1+m^2)^{-1/2}$, $m\in\bN$, admissible. In this case
$\nu/\delta=(1,m)$, so any $2\pi\delta$-periodic odd profile gives
a solution on $\bT^2$.

More generally, let $u_b=M(t)x$, $\theta_b=g(t)\cdot x$,
$p_b=x\cdot\Pi_b(t)x/2$. These fields solve \eqref{eq:mainpde} on
$\bR^2$ when $\tr M=0$, $g'=-M^Tg$, and
$\Pi_b=\bfe_2\otimes g-M'-M^2$ is symmetric. Let $k'=-M^Tk$,
$k(0)\ne0$. Then $(k^\perp)'=Mk^\perp$ and $\beta=-g\cdot k^\perp$
is constant. The amplitudes of vorticity and temperature solve
\begin{equation}\label{eq:amp}
 A'=k_1B,\qquad B'=\frac{\beta A}{|k|^2}.
\end{equation}

\begin{lemma}[Exact wave]\label{lem:exactwave}
Let $\psi$ be smooth, odd and $2\pi$-periodic with $\psi'(0)=1$,
and let $\Psi$ be its mean-zero primitive. For $N>0$ and
$z=Nk\cdot x$, the affine solution admits the exact increment
\begin{equation}\label{eq:wave}
 \begin{aligned}
 \tilu&=\frac{A k^\perp}{N|k|^2}\psi(z),&
 \tiltheta&=\frac{B}{N}\psi(z),\\
 \tilp&=\frac{q}{N^2|k|^2}\Psi(z),&
 q&=Bk_2-\frac{2A}{|k|^2}\,k\cdot Mk^\perp .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The background transports $z$, and $\tilu\cdot\nabla z=0$.
With $b=Ak^\perp/|k|^2$, substitution leaves
$B'=-b\cdot g$ and $b'+Mb+qk/|k|^2=B\bfe_2$.
The first identity is \eqref{eq:amp}. Taking the scalar product of
the second with $k^\perp$ gives $A'=Bk_1$, since $b$ is parallel to
$k^\perp$ and $(k^\perp)'=Mk^\perp$. The scalar product with $k$
gives $q=Bk_2-2k\cdot Mb$, since $(k\cdot b)'=0$.
\end{proof}

At the origin the increments are
\begin{equation}\label{eq:wave-origin}
 \nabla\tiltheta=Bk,\qquad
 \nabla\tilu=A\,\widehat{k}^\perp\otimes\widehat{k},\qquad
 \nabla^2\tilp=q\,\widehat{k}\otimes\widehat{k} .
\end{equation}
For a general smooth flow use $M=\nabla u$, $g=\nabla\theta$ along
each trajectory and $k=F^{-T}n$, where $n$ is the initial covector.
The leading increments for the material phase $Nn\cdot a$ are
\begin{equation}\label{eq:updates}
 \begin{aligned}
 F&\mapsto F\bigl(I+\psi' c\,n^\perp\otimes n\bigr),
 &c(t)&=\int_0^t\frac{A}{|k|^2}\,\rmd s,\\
 \nabla\theta&\mapsto\nabla\theta+\psi' Bk,
 &\nabla u&\mapsto\nabla u+\psi'A\,\widehat{k}^\perp\otimes\widehat{k},\\
 \nabla^2p&\mapsto\nabla^2p+\psi'q\,\widehat{k}\otimes\widehat{k} .
 \end{aligned}
\end{equation}
Here $\psi'=\psi'(Nn\cdot a)$ and $\beta c=B(t)-B(0)$.
These are the terms of order one in the gradient and deformation of a
periodic wave (Section~\ref{sec:step}).
Indeed $Fn^\perp=k^\perp$, so in material coordinates the velocity
gradient increment is a multiple of the fixed square-zero matrix
$n^\perp\otimes n$. This gives the first line by integration.
The other three increments are the derivatives in \eqref{eq:wave}.

\subsection{The return}
For the shear \eqref{eq:shear-origin}, take $k(0)=\bfe_1$, $A(0)=0$
and $B(0)=\epsilon>0$. Now $\beta=G(\nu\cdot\bfe_2)$ and $k\cdot\nu^\perp=-\nu\cdot\bfe_2$ is
constant. With $\gamma:=\delta\sqrt\beta\,t$ one obtains
\begin{equation}\label{eq:vclock}
 k=\bfe_1-\frac{\gamma^2}{2\delta}\nu,\qquad
 P_\delta(\gamma)=\delta^2|k|^2=\frac{\gamma^4}{4}-\delta^2\gamma^2+\delta^2 .
\end{equation}
In rescaled time, with $B_\gamma=\rmd B/\rmd \gamma$, \eqref{eq:amp} becomes
\begin{equation}\label{eq:ampv}
 (P_\delta B_\gamma)_\gamma=(1-\gamma^2/2)B,\qquad
 P_\delta B_\gamma=\delta\sqrt\beta\,A,\qquad B_\gamma(0)=0 .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:onewave}]
Normalize $B(0)=1$. The flux $P_\delta B_\gamma$ is positive up to
$\gamma=\sqrt2$ by \eqref{eq:ampv}, so $B$ increases there. On
$0\le \gamma\le\sqrt\delta$ one has $P_\delta\le5\delta^2/4$ and
$1-\gamma^2/2\ge1/2$. Integrating twice and iterating the positive
integral inequality gives $B(\gamma)\ge\cosh(\sqrt{2/5}\,\gamma/\delta)$.
At $\gamma=\sqrt\delta$ this is at least $e^{c/\sqrt\delta}$, and
$B$ keeps increasing until the return. For the upper bound use $\rmd\tau=\rmd \gamma/\sqrt{P_\delta}$. The system
for $(B,\sqrt{P_\delta}B_\gamma)$ has bounded coefficients on $[0,3]$,
since $P_\delta\sim\delta^2+\gamma^4$ and
$|P_\delta'|/\sqrt{P_\delta}\le C$. This interval has $\tau$-length at
most $C\int_0^3(\delta+\gamma^2)^{-1}\rmd \gamma\le C/\sqrt\delta$. Gronwall's
inequality gives the upper bound.

To locate the zero, normalize instead by $B(1)$. The ratio lies in
$(0,1]$ on $(0,1]$, and its derivative is bounded at some point
of $[1/3,1/2]$ by the mean value theorem. On compact subintervals
of $(0,3]$ the normalized solution and its flux therefore converge
along subsequences to $g$ and $\gamma^4g'/4$. Here $g'=\rmd g/\rmd\gamma$ and
\[
 (\gamma^4g'/4)'=(1-\gamma^2/2)g,\qquad g(1)=1 .
\]
The two solutions $\gamma^{-1}e^{\pm2/\gamma}$ form a basis. Boundedness at
zero selects $g(\gamma)=\gamma^{-1}e^{2-2/\gamma}$, so the whole family converges on compact subintervals of $(0,3]$.
Its limiting flux is $\gamma^2(2-\gamma)g/4$, as plotted in Figure~\ref{fig:return}. On
$[\sqrt2,3]$ the original
amplitude is positive and its flux is strictly decreasing. Thus the
flux vanishes exactly once there, at $\gamma=2+o(1)$. Since $A'=k_1B<0$
at the zero, it is simple. Formula \eqref{eq:vclock} gives $k_1\to-1$
and $\delta k_2\to-2$ at return.

Rescale the unit solution so that $B(t_\delta)|k(t_\delta)|=G_+$.
The three gradient identities follow from \eqref{eq:wave-origin} and
$A'(t_\delta)=B(t_\delta)k_1(t_\delta)=-G_+\delta_+$.
Finally $k\cdot Mk^\perp=tG\delta(k\cdot\nu^\perp)^2\ge0$ and
$k_2\le0$. Since $A\ge0$ and $B>0$ before return, \eqref{eq:wave}
gives the pressure sign.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.83cm,y=0.78cm,font=\small]
 \begin{scope}
  \draw[->] (0,-2.05)--(0,1.36);
  \draw[->] (0,0)--(2.65,0) node[right] {$\gamma$};
  \draw[gray,dotted] (2,0)--(2,-1);
  \draw[thick,domain=0:2.43,samples=50] plot (\x,{1-\x*\x/2});
  \draw (-.04,1)--(.04,1) node[left,xshift=-3pt] {$1$};
  \node[below left] at (0,0) {$0$};
  \node[below left] at (1.4142,0) {$\sqrt2$};
  \node[above] at (2,0) {$2$};
  \node[right] at (.12,1.34) {Horizontal wave number};
 \end{scope}
 \begin{scope}[xshift=5.9cm,y=2.12cm]
  \draw[->] (0,-.82)--(0,.53);
  \draw[->] (0,0)--(2.65,0) node[right] {$\gamma$};
  \draw[gray,dotted] (1.4142,0)--(1.4142,.370);
  \draw[thick,domain=.03:2.43,samples=120]
    plot (\x,{\x*(2-\x)*exp(2-2/\x)/4});
  \node[below left] at (0,0) {$0$};
  \node[below] at (1.4142,0) {$\sqrt2$};
  \node[above right] at (2,0) {$2$};
  \node[right] at (.12,.51) {Wave vorticity};
 \end{scope}
\end{tikzpicture}
\caption{The horizontal wave number vanishes at $\gamma=\sqrt2$ (left).
The vorticity is then maximal and returns to zero at $\gamma=2+o(1)$.
The right panel shows its limit in the normalization
$\delta\sqrt\beta\,A/B(1)$, with $B(1)$ evaluated at $\gamma=1$.}\label{fig:return}
\end{figure}

\subsection{Comparison along a trajectory}
Let $M=\nabla u$, $g=\nabla\theta$ and $\Pi=\nabla^2p$ along a
trajectory of a smooth solution. Differentiating the momentum equation
gives
\begin{equation}\label{eq:hessian-trajectory}
 M'+M^2+\Pi=\bfe_2\otimes g .
\end{equation}

\begin{lemma}[Transverse equation]\label{lem:transverse}
For a wave \eqref{eq:amp} with $k'=-M^Tk$, its gradient amplitude
$d=|k|B$ solves
\begin{equation}\label{eq:transverse}
 d''=\bigl(|\widehat{k}'|^2-\widehat{k}^\perp\cdot\Pi\widehat{k}^\perp\bigr)d .
\end{equation}
Replacing $(M,g)$ by $(M+A\widehat{k}^\perp\otimes\widehat{k},g+Bk)$ in
\eqref{eq:hessian-trajectory} replaces $\Pi$ by
$\Pi+q\widehat{k}\otimes\widehat{k}$.
\end{lemma}

\begin{proof}
Writing $w=k^\perp$, one has $w'=Mw$ and $w''=-\Pi w-\beta\bfe_2$.
The identity $|w|''=\widehat{w}\cdot w''+|w|\,|\widehat{w}'|^2$ gives
\[
 |k|''=|k|\bigl(|\widehat{k}'|^2-\widehat{k}^\perp\cdot\Pi\widehat{k}^\perp\bigr)
        -\beta k_1/|k|.
\]
Using $(|k|^2 B')'=\beta k_1B$ in $(|k|B)''$ cancels the last term.
For the second assertion put $b=Ak^\perp/|k|^2$. Since
$(b\otimes k)^2=0$ and $k'=-M^Tk$, the pressure increment equals
$(B\bfe_2-b'-Mb)\otimes k=q\,\widehat{k}\otimes\widehat{k}$
by the two projections in Lemma~\ref{lem:exactwave}.
\end{proof}

\begin{lemma}[Comparison]\label{lem:compare}
Let $A(0)=0$, $B(0)>0$, $\lambda(t)=\lambda^+_{\max}(\Pi(t))$. If
\begin{equation}\label{eq:budget-traj}
 T|M(0)|+\int_0^T(T-s)\lambda(s)\,\rmd s\le\tfrac12 ,
\end{equation}
then for $0\le s\le t\le T$,
\[
 0<d(s)\le2d(t),\qquad
 d'(t)/d(t)\ge-2\bigl(|M(0)|+\textstyle\int_0^t\lambda(r)\,\rmd r\bigr).
\]
Let $(B_1,A_1)$ be the solution with initial data $(1,0)$. Every
solution of \eqref{eq:amp} satisfies
\[
 \frac{|(B,A)(t)|}{B_1(t)}
 \le C_*\frac{|(B,A)(s)|}{B_1(s)} .
\]
The constant is polynomial in $1+T$, $1+|\beta|$ and
$\sup_{[0,T]}(|k|+|k|^{-1})$.
\end{lemma}

\begin{proof}
Before a first zero let $\tau$ maximize $d$ on $[0,t]$. If $\tau<t$,
then $d'(\tau)=0$ at an interior maximum and $d'(0)\ge-|M(0)|d(0)$
at the left endpoint. Integrating $d''\ge-\lambda d(\tau)$ twice
gives $d(t)\ge d(\tau)/2$ by \eqref{eq:budget-traj}. This excludes
a zero. Integrating once from $0$ gives the slope bound.

The bound for $d$ gives $B_1(s)\lesssim B_1(t)$ with the stated
polynomial dependence. Integration of $A_1'=k_1B_1$
then gives $|A_1(t)|\lesssim B_1(t)$. A second solution is
$(B_1 I,A_1 I+1/B_1)$, where $I'=\beta/(|k|^2 B_1^2)$ and $I(0)=0$.
The two solutions have determinant one. In the transition matrix
from $s$ to $t$, the terms containing $I$ involve only
$I(t)-I(s)$, bounded by $C_*/B_1(s)^2$ after integration.
The preceding bounds on $B_1,A_1$ give the assertion.
\end{proof}

\subsection{Stability of the return}
Throughout this subsection assume $0<\delta\le1/2$. At a return time $a$ set $s:=\sqrt G\,(t-a)$ and $\gamma:=\delta\sqrt{\nu\cdot\bfe_2}\,s$,
and let $T$ be determined by $\gamma(T)=3$. We first control the shear
generated by the returned wave, then the next wave propagating on it.

\begin{lemma}[Shear after return]\label{lem:retire}
Suppose a wave on a stationary trajectory returns at $a$, with
$A(a)=0$, $B(a)>0$ and $B(a)k(a)=-G\nu$. Suppose its parent gradients
$M_o,g_o$ satisfy $|M_o|\le\eta\sqrt G$ and $|g_o|\le\eta G$ on
$[a,T]$, with $\eta\le\delta^3/C$ for an absolute constant $C$.
Then the updated gradients
$M=M_o+A\widehat{k}^\perp\otimes\widehat{k}$, $g=g_o+Bk$ satisfy
\[
 \begin{aligned}
 |M/\sqrt G+s\delta\,\nu^\perp\otimes\nu|&\le C\eta/\delta^2,
 & |g/G+\nu|&\le C\eta/\delta,\\
 |A|&\le C\sqrt G, & |Bk|&\le4G .
 \end{aligned}
\]
\end{lemma}

\begin{proof}
The interval has length $O((\delta\sqrt G)^{-1})$. Integrating
$k'=-M_o^Tk$ gives $k/|k(a)|=-\nu+O(\eta/\delta)$, so
$|k_1|\le2\delta |k(a)|$. As long as $|B|\le2B(a)$, the equation
$A'=k_1 B$ and $B(a)|k(a)|=G$ give $|A|\le C\sqrt G$.
Then $B'=-(g_o\cdot k^\perp)A/|k|^2$ gives
$|B/B(a)-1|\le C\eta/\delta$, closing the bound by continuity.
In particular $A'/G=-\delta+O(\eta/\delta)$. Integrating once more
yields $A/\sqrt G=-s\delta+O(\eta/\delta^2)$.
Substitution in $M$ and $g$ proves the assertions.
\end{proof}

\begin{prop}[Return under perturbations]\label{prop:return}
For sufficiently small $\delta$, suppose the gradients $M,g$ of a smooth
solution on a stationary trajectory satisfy
\begin{enumerate}[label=\textup{(\alph*)}]
\item
$|M/\sqrt G+s\delta\,\nu^\perp\otimes\nu|+|g/G+\nu|
\le\delta^{10}$ on $[a,T]$,
\item
\eqref{eq:budget-traj} on $[0,T]$ and
$|M(0)|+\int_0^T\lambda^+_{\max}(\Pi)\,\rmd t\le\delta\sqrt G$.
\end{enumerate}
Let $A(0)=0$, $B(0)>0$, $|k(a)-\bfe_1|\le\delta^{10}$.
Then $A$ has a first zero $a_+$ after $a+G^{-1/2}$, with $a_+<T$.
The zero is simple and the following bounds are uniform.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\gamma(a_+)=2+o(1)$ and
$\nu_+=-\widehat{k}(a_+)$ is upward with
$\nu_+\cdot\bfe_1=(\tfrac12+o(1))\delta$.
\item $d(a_+)\ge e^{c/\sqrt\delta}
\sup_{[0,a+G^{-1/2}]}d$ and $\sup_{[0,T]}d\le C d(a_+)$.
\item $q\le0$ on $[a+G^{-1/2},T]$.
\end{enumerate}
\end{prop}

\begin{proof}
Let $k^0$ be the exact covector in \eqref{eq:vclock}.
In time $s$ the unperturbed covector propagator from $r$ to $s$ is
$I+\delta(s^2-r^2)\nu\otimes\nu^\perp/2$, of norm $O(\delta^{-1})$.
Variation of constants thus gives
$\sup|k-k^0|\le C\delta^9+C\delta^8\sup|k|\le C\delta^7$ after
absorption, since $\sup|k^0|\le C/\delta$. At $a$,
$\beta=-g\cdot k^\perp=G(\nu\cdot\bfe_2)(1+O(\delta^{10}))$.
Thus $(|k|^2 B')'=\beta k_1B$ takes the form
\begin{equation}\label{eq:ampv-pert}
 (\delta^2|k|^2 B_\gamma)_\gamma=(1-\gamma^2/2+O(\delta^7))B,\qquad
 \delta^2|k|^2=P_\delta(\gamma)(1+O(\delta^7)).
\end{equation}

By Lemma~\ref{lem:compare}, $B(a)>0$ and
$\sigma=G^{-1/2}B'(a)/B(a)\ge-3\delta$, since
$|\partial_t\log|k||\le|M|$ and $|M(a)|\le\delta^{10}\sqrt G$.
For $0\le s\le1$ the equation
$(|k|^2 B_s)_s=(\beta/G)k_1B$ converges, in first-order form, to
$B_{ss}=B$. Its normalized solutions with data $(1,0)$ and $(0,1)$
converge in $C^1$ to $\cosh s$ and $\sinh s$.
Their combination with coefficients $1,\sigma$ therefore has positive
value and derivative at $s=1$, uniformly for $\sigma\ge-3\delta$.
For $1\le s\le c/\sqrt\delta$, one has $|k|^2\le2$ and
$(\beta/G)k_1\ge1/4$. Two integrations give
$B(s)\ge B|_{s=1}\cosh((s-1)/\sqrt8)$.

Normalize $B$ by $B|_{\gamma=1}$. On each compact subinterval of
$(0,3]$ the coefficients in \eqref{eq:ampv-pert} converge to those of
\eqref{eq:ampv} at $\delta=0$. Starting at $s=1$ the normalized
amplitude is positive and increasing through $\gamma=1$.
Its flux is bounded at some point of $[1/3,1/2]$ by the mean value
theorem and the bound on $\delta^2|k|^2$. The compactness
and uniqueness argument of Proposition~\ref{prop:onewave} gives the same
limit $(g,\gamma^2(2-\gamma)g/4)$, $g=e^{2-2/\gamma}/\gamma$. The flux is positive from
$s=1$ to $\gamma=3/2$ by monotonicity away from $\sqrt2$ and convergence
near $\sqrt2$. Thereafter it is strictly decreasing since $B>0$ and
$k_1<0$. Its unique zero has $\gamma=2+o(1)$ and $A'=k_1B<0$.
The covector estimate gives the outgoing inclination.
The lower gain follows from monotonicity up to return and
$\sup_{t\le a+G^{-1/2}}d(t)\le2d(a+G^{-1/2})$.
On $[a_+,T]$ we have $B(t)\sim B(a_+)$ and $|k|\sim\delta^{-1}$.
Before return, $d(t)\le2d(a_+)$ by Lemma~\ref{lem:compare}.

Finally, $k\cdot Mk^\perp/\sqrt G=s\delta(k\cdot\nu^\perp)^2
+O(\delta^8)$ with $k\cdot\nu^\perp=-\nu\cdot\bfe_2+O(\delta^7)$.
For $s\ge1$ this is positive, and $k_2<0$ by \eqref{eq:vclock}
and the covector estimate. Thus $q<0$ until return. Thereafter
$Bk_2\le-cB(a_+)/\delta$, whereas the other term of $q$ has magnitude
at most $CB(a_+)\delta$, since $|A|\le CB(a_+)/(\delta\sqrt G)$,
$|k|\sim\delta^{-1}$ and $|k\cdot Mk^\perp|\le C\sqrt G$.
\end{proof}

\section{Pressure and the endpoint problem}\label{sec:pressure}

\subsection{Coercivity and the initial velocity}
Prescribing the two endpoints of a particle path leads to an
energy estimate for its displacement. The positive part of the
pressure Hessian controls this energy through a one-dimensional
inequality in time. In the following statements $\Pi$ may be any smooth
symmetric matrix field evaluated along a smooth area-preserving path
$X(t,a)$ with $X(0,a)=a$. Integrals in $a$ are over $\bT^2$.

\begin{lemma}[Endpoint coercivity]\label{lem:coercive}
If
\[
 \kappa=1-\sup_a\int_0^T \frac{t(T-t)}{T}\,
       \lambda^+_{\max}(\Pi(t,a))\,\rmd t>0 ,
\]
then for every $Y\in H^1_0((0,T);L^2)$,
\[
 \int_0^T\!\!\int (|Y_t|^2-Y\cdot\Pi Y)\,\rmd a\,\rmd t
 \ge\kappa\int_0^T\!\!\int |Y_t|^2\,\rmd a\,\rmd t .
\]
\end{lemma}

\begin{proof}
At each label,
$Y(t)=\int_0^T(\I_{[0,t]}(s)-t/T)Y_s(s)\,\rmd s$.
The squared $L^2$ norm of the kernel is $t(T-t)/T$. Apply
Cauchy--Schwarz and integrate the resulting bound against
$\lambda^+_{\max}(\Pi)$.
\end{proof}

For stage $j$, let $T_j\le T_0$ be the endpoint in \eqref{eq:window}. The bound
\begin{equation}\label{eq:budget}
 b_j=T_0^2\sup\lambda^+_{\max}(\nabla^2p_j)
               +T_0\sup|\nabla u_j(0)|\le\tfrac18
\end{equation}
implies both \eqref{eq:budget-traj} and $\kappa\ge 1-b_j/6$ on each
trajectory. The suprema range over all positions and, for the pressure,
all times in $[0,T_j]$.

Let $F=\nabla_a X$ and set $Y=Fw$. By change of variables,
$Y\circ X^{-1}$ is divergence free in space precisely when $w$ is
divergence free in the labels. The linear endpoint problem is
\begin{equation}\label{eq:jacobi}
 Y_{tt}+\Pi Y+F^{-T}\nabla_a\pi=f,\qquad
 \nabla_a\cdot w=0,\qquad w(0)=w(T)=0 .
\end{equation}
Testing against $Fz$ for divergence-free $z\in H^1_0((0,T);L^2)$
gives
\begin{equation}\label{eq:jacobi-weak}
 \cB(w,z)=\int_0^T\!\!\int
  \bigl[(Fw)_t\cdot(Fz)_t-\Pi Fw\cdot Fz\bigr]\,\rmd a\,\rmd t
 =-\int_0^T\!\!\int f\cdot Fz\,\rmd a\,\rmd t .
\end{equation}

\begin{lemma}[Linear endpoint problem]\label{lem:linear}
For $\kappa>0$ and $f\in L^2$, \eqref{eq:jacobi-weak} has a unique
solenoidal solution $w\in H^1_0((0,T);L^2)$, and
\[
 \|w\|_{H^1_t L^2}\le
 \frac{T}{\kappa}\|F^{-1}\|_\infty
 \bigl(1+T+T\|F_t\|_\infty\|F^{-1}\|_\infty\bigr)\|f\|_{L^2}.
\]
If $\bP$ is the Leray projection in the labels, the flux
$\Phi=\bP(F^TY_t)$ satisfies
\begin{equation}\label{eq:flux-eq}
 \Phi_t=\bP(F^Tf+F_t^TY_t-F^T\Pi Y).
\end{equation}
Both $Y_t$ and $w_t$ are continuous in time with values in $L^2$, and
$Y_t(0)=w_t(0)=\Phi(0)$.
\end{lemma}

\begin{proof}
Since $w=F^{-1}Y$ and $w_t=F^{-1}(Y_t-F_tw)$, the inequality
$\|Y\|_{L^2}\le T\|Y_t\|_{L^2}$ controls $\|w\|_{H^1_tL^2}$ by
$\|Y_t\|_{L^2}$ with the displayed deformation factor.
Lemma~\ref{lem:coercive} gives coercivity in $w$, so Lax--Milgram
gives a unique solution. Testing with $w$ gives
$\kappa\|Y_t\|_{L^2}^2\le\|f\|_{L^2}\|Y\|_{L^2}$ and hence the bound.
Expanding $(Fz)_t$ gives \eqref{eq:flux-eq} distributionally. Its
right side belongs to $L^2$, hence $\Phi$ is continuous.
On solenoidal fields the operator $\bP F^TF$ is bounded below by
$\|F^{-1}\|_\infty^{-2}$ as a quadratic form. Thus
$w_t=(\bP F^TF)^{-1}(\Phi-\bP F^TF_tw)$ is continuous, as is
$Y_t=Fw_t+F_tw$. At time zero $F=I$ and $w=0$.
\end{proof}

To recover the Eulerian perturbation of an exact background $(U,\Theta)$,
write $D_t=\partial_t+U\cdot\nabla$. Its linearized equations are
\begin{equation}\label{eq:linearized}
 D_t v+v\cdot\nabla U+\nabla p'=h\bfe_2+f_u,\qquad
 D_t h+v\cdot\nabla\Theta=f_\theta,\qquad \nabla\cdot v=0 .
\end{equation}
The displacement satisfies $Y_t=v\circ X+(\nabla U\circ X)Y$.
Since $(h\circ X+(\nabla\Theta\circ X)\cdot Y)_t=f_\theta\circ X$,
differentiation of the displacement equation and
\eqref{eq:hessian-trajectory} give \eqref{eq:jacobi} with
\begin{equation}\label{eq:recover}
 \begin{gathered}
 H=h(0)+\int_0^t f_\theta\circ X\,\rmd s,\qquad
 f=f_u\circ X+H\bfe_2,\\
 v\circ X=Fw_t,\qquad h\circ X=H-\nabla_a\Theta(0)\cdot w .
 \end{gathered}
\end{equation}
These identities also recover a solution of \eqref{eq:linearized}
from the endpoint solution. The condition $Y(T)=0$ determines
$v(0)=\Phi(0)$.

\subsection{Periodic profiles and the initial shear}
An amplifying wave lowers the pressure Hessian at its centre. We
choose its periodic profile so that at other phases the opposite
increment is small.

\begin{lemma}[One-sided profiles]\label{lem:onesided}
For each integer $m\ge2$ there is an odd trigonometric polynomial $\psi_m$
of degree $m-1$ with $\psi'_m(0)=1$ and
$-1/(m-1)\le\psi'_m\le1$. Its derivative has nonnegative Fourier
coefficients summing to one. For every symmetric matrix $\Pi$, unit
vector $e$ and real $q$,
\[
 \lambda_{\max}(\Pi+\psi'_m q\,e\otimes e)
 \le \max\{\lambda_{\max}(\Pi),\lambda_{\max}(\Pi+q\,e\otimes e)\}
       + |q|/(m-1).
\]
\end{lemma}

\begin{proof}
Use the Fej\'er kernel $K_m(z):=m^{-1}|\sum_{l=0}^{m-1}e^{ilz}|^2$.
Define $\psi_m$ by $\psi_m(0)=0$ and $\psi'_m=(K_m-1)/(m-1)$.
The kernel is even, has mean one, attains its maximum $m$ at zero and has
nonnegative Fourier coefficients. The matrix inequality follows by
convexity of $\lambda_{\max}$ when $0\le\psi'_m\le1$ and by the
operator norm bound $|q|/(m-1)$ otherwise.
\end{proof}

In particular $|\partial_z^r\psi_m'|\le(m-1)^r$ and its norm
\eqref{eq:gevrey} is at most $2$ at radius $1/(2m)$.

\begin{lemma}[Gevrey cutoffs]\label{lem:cutoff}
Fix a Gevrey order $\sigma>1$. There are $a_\sigma>0$ and an even function
$0\le\varphi\le1$, equal to one on $[-1/2,1/2]$ and supported in
$[-7/8,7/8]$, with $|\varphi^{(r)}|\le a_\sigma^{-r}(r!)^\sigma$.
A product $\prod_i\varphi(y_i/\ell)$ obeys the same bound for every
multi-index of order $r$, with $a_\sigma\ell$ in place of $a_\sigma$.
\end{lemma}

\begin{proof}
Convolve $\I_{[-3/4,3/4]}$ successively with the uniform probability
measures on $[-a_\sigma j^{-\sigma},a_\sigma j^{-\sigma}]$, choosing
$\sum_j a_\sigma j^{-\sigma}<1/8$~\cite[Lemma~3.3]{Rainer}. The $r$th derivative of
the limit is bounded by differentiating the first $r$ measures once
each, at total variation cost $a_\sigma^{-r}(r!)^\sigma$. For products use
$\prod_i\alpha_i!\le |\alpha|!$.
\end{proof}

\begin{lemma}[Base shear]\label{lem:base}
Let $\delta_0$ be admissible and sufficiently small,
$\nu_0=(\delta_0,\sqrt{1-\delta_0^2})$, and
$T_0=3/(\delta_0\sqrt{G_0\,\nu_0\cdot\bfe_2})$.
There is an odd shear \eqref{eq:shear} released from rest, with
$\nabla\theta(0,0)=-G_0\nu_0$, such that on $[0,T_0]$
\[
 \begin{aligned}
 |\nabla\theta|+|\nabla^2p|&\le4G_0,&
 |\nabla u|&\le C\sqrt{G_0},\\
 \lambda^+_{\max}(\nabla^2p)&\le CG_0\delta_0^4,&
 |F|+|F^{-1}|&\le C/\delta_0 .
 \end{aligned}
\]
In particular $b_0\le C\delta_0^2$. For $G_0$ as in
\eqref{eq:gradients}, the norms \eqref{eq:gevrey} of these fields
$F^{\pm1},\nabla u,\nabla\theta,\nabla^2p$ are at most $G_0^2$ at
radius $\rho_0=a_\sigma\delta_0^5/2\ge G_0^{-1}$.
\end{lemma}

\begin{proof}
Let $\chi$ be the $2\pi$-periodization of
$\varphi(\cdot/\delta_0^4)$, with mean $\bar\chi\le\delta_0^4$.
Choose $f(0)=0$ and
\[
 f'(s)=-G_0\,\frac{\chi(s/\delta_0)-\bar\chi}{1-\bar\chi}.
\]
The derivative is even and has zero mean on a period, so $f$ is odd
and $2\pi\delta_0$-periodic. Its derivative has magnitude at most
$2G_0$ and positive part at most $2G_0\delta_0^4$.
In \eqref{eq:shear}, $\nabla^2p$ is this derivative times
$(\nu_0\cdot\bfe_2)\nu_0\otimes\nu_0$.
The remaining bounds follow from
\[
 F^{\pm1}=I\pm\tfrac12 t^2\delta_0\,\nu_0^\perp\otimes\nabla\theta(0),\qquad
 \nabla u=t\delta_0\nu_0^\perp\otimes\nabla\theta .
\]
One label derivative of $\chi(\nu_0\cdot a/\delta_0)$ costs at most
$(a_\sigma\delta_0^5)^{-1}$ in addition to the Gevrey factorial.
At half this radius the norm is bounded by the geometric sum $2$.
\end{proof}

\section{The nonlinear endpoint problem}
We correct the particle equation while preserving the endpoint maps.
The estimates distinguish derivatives of amplitudes from derivatives
of phases.

\subsection{Derivatives on translated phases}
For $M_i\in\bZ^2$ write $z_i=M_i\cdot a+\zeta_i$. Each
$\zeta\in\bT^j$ defines a translated torus (a \emph{fiber}),
with $\zeta=0$ giving the physical phases. For a function of
$y=(a,z_1,\ldots,z_j)$, denote its restriction to this torus by
$f_\zeta$. Then $(Df)_\zeta=\nabla_a f_\zeta$, where
$D=\nabla_a+\sum_iM_i\partial_{z_i}$.
For the Gevrey order $\sigma$ fixed above, set
\begin{equation}\label{eq:gevrey}
 \|f\|_r=\sum_{m\ge0}\frac{r^m}{(m!)^\sigma}
      \max_{|\alpha|=m}\|\partial_y^\alpha f\|_\infty .
\end{equation}
The supremum includes time. Write $\|f\|_{r;E}$ if each derivative
is measured in the fiber norm $E$ before taking the supremum over
$\zeta$. Brackets $[f]_{r;E}$ omit the zeroth order.

\begin{lemma}[Gevrey estimates]\label{lem:gevrey}
For $0<s<r\le1$, the following estimates hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\|hg\|_E\le\|h\|_\infty\|g\|_E$ for scalar multipliers $h$, then
$\|fg\|_{r;E}\le\|f\|_r\|g\|_{r;E}$.
\item\label{item:gev-positive} $[f]_s\le(s/r)\|f\|_r$.
\item
$\|\partial_i f\|_{s;E}\le C_\sigma r^{-1}(1-s/r)^{-\sigma}\|f\|_{r;E}$.
\item If $g\ge g_*>0$ and $[g]_r\le g_*/2$,
then $\|g^{-1}\|_r\le2/g_*$.
\end{enumerate}
\end{lemma}
\begin{proof}
In Leibniz's rule the terms of orders $i,m-i$ carry total coefficient
$\binom mi$, and $\binom mi(i!)^\sigma((m-i)!)^\sigma\le(m!)^\sigma$.
The same estimate applied to $g g^{-1}=1$, first up to a finite order,
gives $g_*[g^{-1}]_r\le[g]_r\|g^{-1}\|_r$. The two radius estimates follow
from $(s/r)^m\le s/r$ for $m\ge1$ and
$\sup_m(m+1)^\sigma(s/r)^m\lesssim_\sigma(1-s/r)^{-\sigma}$.
\end{proof}

\begin{lemma}[Fiber estimates]\label{lem:fibers}
Let $R=1+\sum_i|M_i|$ and $d=j+2$. Write $\Delta_D=D\cdot D$ and
take $\Delta_D^{-1}$ to vanish on constants on each physical fiber.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The fiberwise Leray projection $\bP_D$,
the fiber mean and $D\Delta_D^{-1}$ commute with all independent
derivatives. Their operator norms on a fiber are those on $\bT^2$.
\item $\|Df\|_{s;E}\le C_\sigma Rr^{-1}
(1-s/r)^{-\sigma}\|f\|_{r;E}$.
\item\label{item:fib-embed} For $h=r-s$,
$\|f\|_s\le(C_\sigma d/h)^{C_\sigma d}\|f\|_{r;L^2(\bT^d)}$, where the
last norm takes all $d$ variables in $L^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
On the Fourier mode $(m,\ell)$ the physical frequency is
$m+\sum_i\ell_i M_i$. This proves the multiplier statement, including
its action at zero frequency. The derivative estimate follows from
Lemma~\ref{lem:gevrey}. For the last inequality use Fourier
Cauchy--Schwarz with $d+2$ derivatives and apply the derivative estimate
on $d+2$ equal subdivisions of the radius loss $h$.
\end{proof}

\subsection{The inverse of the Jacobi operator}
For divergence-free label fields, the coefficients in
\eqref{eq:jacobi-weak} are the blocks of the matrix in
\begin{equation}\label{eq:form-coeff}
 \cB(w,z)=\int_0^T\!\!\int
 \binom{w_t}{w}\cdot
 \begin{pmatrix}
   F^TF & F^TF_t\\ F_t^TF & F_t^TF_t-F^T\Pi F
 \end{pmatrix}
 \binom{z_t}{z}\,\rmd a\,\rmd t .
\end{equation}
\begin{lemma}[Gevrey regularity of the endpoint inverse]\label{lem:gevrey-inverse}
Suppose on every fiber that $\cB(w,w)\ge L^{-1}\|w\|_{H^1_tL^2}^2$
and $F^TF\ge L^{-1}I$. Suppose each block in \eqref{eq:form-coeff}
has positive-order norm at radius $r$ at most $c/L$ for a sufficiently
small absolute $c$. Then
\[
 \|w\|_{r;H^1_tL^2}+\|w_t\|_{r;C_tL^2}
 \le C\|F^Tf\|_{r;L^2_tL^2},
\]
where $C$ is polynomial in $L$, $T+T^{-1}$ and one plus the norms
of the blocks at radius $r$. For continuous forces,
$\|w_{tt}\|_{r;C_tL^2}\le C'\|F^Tf\|_{r;C_tL^2}$, with the same
polynomial dependence for $C'$ and additional polynomial dependence
on the time derivatives of the two upper blocks.
\end{lemma}
\begin{proof}
Independent translations carry fibers isometrically to fibers and
commute with $D$. Take their difference quotients in the weak equation.
Coercivity gives the differentiated equation at every finite order by
weak compactness and preserves the solenoidal constraint. Apply
coercivity to the differentiated form \eqref{eq:form-coeff}
and sum over the orders. By the product estimate of
Lemma~\ref{lem:gevrey}, the terms in which a derivative hits
a coefficient contribute at most $4c\|w\|_{r;H^1_tL^2}$ after
multiplication by $L$. Absorption gives the $H^1_tL^2$ estimate.
For $Y=Fw$ the flux $\Phi=\bP_D(F^TY_t)$ obeys
\[
 \Phi_t=\bP_D\bigl(F^Tf+F_t^TFw_t+(F_t^TF_t-F^T\Pi F)w\bigr).
\]
The same blocks thus bound $\Phi$ in $H^1_tL^2$, hence in $C_tL^2$. Solve
\[
 \bP_D(F^TFw_t)=\Phi-\bP_D(F^TF_tw)
\]
on solenoidal fields, using the lower bound on $F^TF$ and the
same commutator estimate. This gives the asserted bound for $w_t$,
including its initial trace. Differentiating this identity in time
and using \eqref{eq:flux-eq} gives the stated bound for $w_{tt}$.
\end{proof}

\subsection{Correction of an approximate flow}
With prescribed initial temperature $\theta_0$ and terminal map $X^0(T)$,
the material equations are
\begin{equation}\label{eq:endpoint}
 \begin{gathered}
 X_{tt}+(DX)^{-T}Dp=\theta_0\bfe_2,\qquad \det DX=1,\\
 X(0,a)=a,\qquad X(T,a)=X^0(T,a).
 \end{gathered}
\end{equation}
Write $|f|_{r,m}=\|f\|_{r;C_tH^m(\bT^2)}$. Products satisfy the algebra
estimate for $m\ge2$. Passing from a fiber $L^2$ estimate to $H^m$ on
radius $r-h$ costs at most $C_{m,\sigma}(R/h^\sigma)^m$ by
Lemma~\ref{lem:fibers}. Set
\[
 F=DX,\qquad g=F^{-T}Dp,\qquad \Pi=(Dg)F^{-1},\qquad
 \mathcal R(X,p)=X_{tt}+g-\theta_0\bfe_2 .
\]
Here $p$ is the material pressure, so $\Pi$ is its Eulerian Hessian
pulled back by $X$. In $DX$ the derivative of the identity lift is $I$.

\begin{prop}[Correction with prescribed endpoints]\label{prop:newton}
Fix $m\ge5$ and $\sigma>1$. Let $X^0(0)=a$, let $X^0-a$ be periodic, and
assume $\det DX^0=1$ on each fiber. Fix the terminal map $X^0(T)$ and the
material temperature $\theta_0$. Suppose the coefficients at $(X^0,p^0)$
satisfy Lemma~\ref{lem:gevrey-inverse} at radius $r\le1$, with a
sufficiently small $c$. Let $P\ge2$ bound $L,T+T^{-1},r^{-1},R$, the
norms $|X^0-a|_{r,m}$ including its first two time derivatives, and
$|p^0|_{r,m},|\theta_0|_{r,m}$. Take pressures of fiber mean zero.
If $|\mathcal R(X^0,p^0)|_{r,m}\le c_mP^{-C_m}$, there is an exact
solution of \eqref{eq:endpoint} with
\[
 |X-X^0|_{r/2,m}+|p-p^0|_{r/2,m}
 \le C_m P^{C_m}|\mathcal R(X^0,p^0)|_{r,m},
\]
including the first two time derivatives of $X-X^0$. Here $C_m,c_m$
may depend on $\sigma$. On the untranslated fiber, if $X^0$ and
$\theta_0$ are odd in the label and $p^0$ is even, the corrected
$X$ is odd and $p$ is even.
\end{prop}
\begin{proof}
A tangent displacement $Y=Fw$ has $D\cdot w=0$. For a material pressure
variation $\delta p$ put $\pi=\delta p-g\cdot Y$. Differentiating $g$
gives $\delta g=\Pi Y+F^{-T}D\pi$. The Newton equation is thus
\eqref{eq:jacobi} with $f=-\mathcal R(X,p)$ and zero endpoint values.
Lemma~\ref{lem:gevrey-inverse} bounds $Y,Y_t,Y_{tt}$, while
$D\pi=F^T(f-Y_{tt}-\Pi Y)$ determines the pressure up to its mean.
After shrinking the radius by $h$ we obtain
\begin{equation}\label{eq:newton-linear}
 |Y|_{s-h,m}+|\delta p|_{s-h,m}
 \le C_m(P/h)^{C_m}|\mathcal R(X,p)|_{s,m},
\end{equation}
including $Y_t$ and $Y_{tt}$. To keep the inverse uniform at the
current radius $s$, measure the distance to the starting pair by
\[
 \sum_{q=0}^2 |\partial_t^q(X-X^0)|_{s,m}+|p-p^0|_{s,m}.
\]
On area-preserving maps, $F^{-T}=\operatorname{cof}F$ is linear in $F$.
The product estimates and the fiber embedding
$H^m\hookrightarrow W^{2,\infty}$ therefore control the changes of
the form blocks and of $F^TF$ by $C_mP^{C_m}$ times this distance,
for distance at most one. Choosing the initial positive-order block
bound with a factor of two to spare, and keeping the distance below
$c_mP^{-C_m}$, preserves the coercivity and absorption bounds
with a fixed change of constants.

To restore the determinant, put $Z=Y+FDb$. The Piola identity and the
two-dimensional determinant formula give
$\det(F+DZ)=1+\Delta_D b+\det DZ$. Thus
$Db=-D\Delta_D^{-1}\det D(Y+FDb)$, whose source has zero fiber mean
by integration by parts. On radius $s-2h$ one additional derivative
bounds $F,F_t,F_{tt}$ in the fiber $H^m$ norm by $C_m(P/h)^{C_m}$.
The multiplier $D\Delta_D^{-1}$ maps $H^{m-1}$ to $H^m$. Thus the
quadratic determinant map for $Db$ has Lipschitz constant at most
$C_m(P/h)^{C_m}(|Y|_{s-h,m}+|Db|_{s-2h,m})$ on its ball about zero.
It gives $Z-Y$ quadratic in $Y$ for a sufficiently small Newton step.
Differentiating this fixed-point equation once or twice in time gives
the same invertible linear part and quadratic sources. At both endpoints
$Z=0$. The new map is locally invertible and has degree one.

On area-preserving maps $F^{-T}=\operatorname{cof}F$ is linear in $F$.
After the update $(Z,\delta p)$ the surviving residual is therefore
\[
 (Z-Y)_{tt}+\operatorname{cof}(D(Z-Y))Dp+
                  \operatorname{cof}(DZ)D\delta p .
\]
It is bounded on radius $s-3h$ by $C_m(P/h)^{C_m}$
times the squared old residual. Taking $s_k=r(1/2+2^{-k-1})$ and
$3h_k=s_k-s_{k+1}$, the errors
$e_k=|\mathcal R(X_k,p_k)|_{s_k,m}$ satisfy
$e_{k+1}\le C_mP^{C_m}2^{C_m k} e_k^2$.
After increasing $C_m$, the rescaled errors
$C_mP^{C_m}2^{C_m(k+1)}e_k$ are bounded at each step by the
square of the preceding one. For sufficiently small $P^{C_m}e_0$
the corrections therefore sum to the claimed bound by
\eqref{eq:newton-linear}. Every step preserves odd symmetry.
\end{proof}

\section{Realization of a periodic wave}\label{sec:step}
We construct an exact periodic wave with the four prescribed
increments in \eqref{eq:updates}. Fix its parent
flow $X$ on $[0,T]$. Its fields below are pulled
back by $X$. The new angle $z$ has carrier $Nn\in\bZ^2$. Write
$D_+=D+Nn\partial_z$, $k=F^{-T}n$, and $\mu=R/N$, where $R$ is the
sum of the old frequencies plus one.

\subsection{Recovering spatial gradients}
\begin{lemma}[Material div--curl estimate]\label{lem:divcurl}
Suppose $X$ is an area-preserving diffeomorphism on each fiber,
$F=DX$, and $\|F\|_r+\|F^{-1}\|_r\le M$ for $0<r\le1$.
For a periodic vector field $v$, let $H=(\nabla v)\circ X$ and let $d,c$ denote the pullbacks
of its divergence and curl. If $p\ge C_\sigma(1+\log(R(1+M)/r))$ and
$s=r/(C_\sigma pM^2)$, then
$\|H\|_s\le C_\sigma p(\|d\|_r+\|c\|_r)$.
\end{lemma}
\begin{proof}
The identities $\Delta v_1=\partial_1\Div v-\partial_2\operatorname{curl}v$
and $\Delta v_2=\partial_2\Div v+\partial_1\operatorname{curl}v$
express each gradient entry through two operators
$\partial_i\partial_j\Delta^{-1}$ on the physical torus. Each has
$L^p$ norm at most $p-1$ for $p\ge2$ by
\cite[Corollary~4.1]{ApplebaumBanuelos}, applied to the compact group
$\bT^2$ with a single matrix entry.

For the bound $Cp$ used below, the Fourier symbol has modulus at most
one and the kernel satisfies $|\nabla K(x)|\le C|x|^{-3}$ off the
origin. Indeed the periodic Green function differs from the logarithmic
fundamental solution by a smooth function near zero. For
$\lambda$ above the mean of $|f|$, use the dyadic decomposition at
height $\lambda$. Then
the good part has squared $L^2$ norm at most $C\lambda\|f\|_1$ and
the bad squares have total area at most $\|f\|_1/\lambda$. For each
mean-zero bad part, subtract the kernel at the center of its square.
Outside the tripled square of side comparable to $h$, the integrated
kernel difference is bounded by $C\int_h^\infty h r^{-2}\,\rmd r$.
Together with the $L^2$ bound on the good part this gives weak type
$(1,1)$. For smaller $\lambda$ the weak bound follows from the area
of the torus.
Interpolating with $L^2$ gives norm $C/(q-1)$ for $1<q\le4/3$,
and self-adjointness gives $Cp$ for $p\ge4$. Interpolation covers
$2\le p\le4$.

Area preservation gives the same bound in material $L^p$.
For an independent derivative,
differentiate $D(v\circ X)=HF$. The difference between
$D\partial^\alpha(v\circ X)F^{-1}$ and $\partial^\alpha H$ is a sum
of $(\partial^{\alpha-\eta}H)(\partial^\eta F)F^{-1}$,
$0<\eta\le\alpha$, with the Leibniz coefficients. The first matrix
is a pulled-back gradient, and its trace and skew part are controlled
by $\partial^\alpha(d,c)$ and this difference. At radius $2s$ the
commutator therefore costs $CpM[F]_{2s}\le1/2$ and can be absorbed.
On a disk of radius $h$, rescaled Sobolev embedding for $p\ge4$ gives
$\|g\|_\infty\le Ch^{-2/p}(\|g\|_p+h\|\nabla g\|_p)$, uniformly in
$p$. Taking $h=s/(C_\sigma R)$ absorbs the physical derivative in the
loss from $2s$ to $s$, while $h^{-2/p}$ is bounded.
\end{proof}
\begin{cor}\label{cor:parent}
If $\|F^{\pm1}\|_r$, $\|D\theta_0\|_r$ and $\|\omega(0)\|_r$ are at
most $M$, then, for the exponent $p$ of Lemma~\ref{lem:divcurl},
$\nabla u,\nabla^2p,F_t,F_{tt}$ have norms bounded by
$[C(1+T)pM]^C$ at radius $r/[C(1+T)pM]^C$.
\end{cor}
\begin{proof}
Use $\nabla\theta=F^{-T}D\theta_0$ and integrate
$\dot\omega=\partial_1\theta$. Apply the lemma first to $u$, then to
$\nabla p$ using $\Delta p=\partial_2\theta-\tr((\nabla u)^2)$.
Finally $F_t=(\nabla u)F$ and
$F_{tt}=(\bfe_2\otimes\nabla\theta-\nabla^2p)F$.
\end{proof}

\subsection{Expansion in the new angle}
Use a stream function $N^{-2}\Sigma$, a temperature increment
$N^{-1}\Theta$, and an additional solenoidal Eulerian velocity
$N^{-2}v$ independent of $z$. In the profile formulas below,
$v$ and its coefficients $v_l$ inside expressions in parent labels
stand for $v\circ X$ and $v_l\circ X$, respectively. Physical curls
are taken before pullback. The total velocity increment in parent labels is
$N^{-1}FV$, where
\begin{equation}\label{eq:relvel}
 V=n^\perp\Sigma_z+N^{-1}\widetilde V,\qquad
 \widetilde V=D^\perp\Sigma+F^{-1}v .
\end{equation}
Writing $C_X=F^{-1}F^{-T}$, its vorticity is
\begin{equation}\label{eq:relvort}
 \Omega=|k|^2\Sigma_{zz}
 +N^{-1}\{2C_Xn\cdot D\Sigma_z+[D\cdot(C_Xn)]\Sigma_z\}
 +N^{-2}\{D\cdot(C_XD\Sigma)+\operatorname{curl}v\}.
\end{equation}
Here the curl of $v$ is its physical curl pulled back by $X$. Since
$n\cdot n^\perp=0$, relative transport is $N^{-1}\mathcal T$, with
$\mathcal T=V\cdot D+(n\cdot\widetilde V)\partial_z$. Thus the two
scalar equations are
\begin{equation}\label{eq:residual-eqs}
 \begin{aligned}
 \Omega_t-k_1\Theta_z
  & =N^{-1}\bigl((F^{-1}\bfe_1)\cdot D\Theta-\mathcal T\Omega-V\cdot D\omega\bigr),\\
 \Theta_t+V\cdot D\theta_0&=-N^{-1}\mathcal T\Theta .
 \end{aligned}
\end{equation}
Use the expansions
\[
 \Sigma=\sum_{l\ge0}N^{-l}\sigma_l,\quad
 \Theta=\sum_{l\ge0}N^{-l}(\vartheta_l+N^{-1}h_l),\quad
 v=\sum_{l\ge0}N^{-l}v_l .
\]
Write $\langle f\rangle=(2\pi)^{-1}\int_0^{2\pi} f\,\rmd z$ and
$Qf=f-\langle f\rangle$. The profiles $\sigma_l,\vartheta_l$ have mean zero
and $h_l,v_l$ are independent of $z$. For a formal series $f$ let
$[f]_l$ denote the coefficient of $N^{-l}$, zero for $l<0$. Set
$Y_l=\partial_z^{-1}Q[\Omega]_l$, using the primitive with zero mean.
\begin{lemma}[Coefficient equations]\label{lem:expansion}
The coefficients are determined in the following order.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $(B_1,A_1)$ solves \eqref{eq:amp} with
initial values $(1,0)$, then
$\vartheta_0=\epsilon\chi B_1\psi$,
$\sigma_0=\epsilon\chi A_1\Psi/|k|^2$, and
$Y_0=\epsilon\chi A_1\psi$, where $\Psi'=\psi$.
\item For $l\ge1$, the pair $(\vartheta_l,Y_l)$ has
zero initial data. With negative-index profiles set to zero,
the vorticity formula gives
\[
 |k|^2\partial_z\sigma_l=Y_l-2C_Xn\cdot D\sigma_{l-1}
   -[D\cdot(C_Xn)]\sigma_{l-1}
   -\partial_z^{-1}D\cdot(C_XD\sigma_{l-2}).
\]
Substituting this expression in the first of the following equations
gives a closed system for the pair.
\[
 \begin{aligned}
 (\vartheta_l)_t&=\beta\partial_z\sigma_l
       -Q[\widetilde V\cdot D\theta_0+\mathcal T\Theta]_{l-1},\\
 (Y_l)_t&=k_1\vartheta_l+\partial_z^{-1}Q
    [(F^{-1}\bfe_1)\cdot D\Theta-\mathcal T\Omega-V\cdot D\omega]_{l-1}.
 \end{aligned}
\]
\item At order $N^{-2-l}$ the means $v_l,h_l$
solve \eqref{eq:linearized} with zero initial temperature variation
and zero displacement at both ends. Their forces in parent labels are
\[
 -D\cdot\langle[FV\otimes V]_l\rangle,\qquad
 -D\cdot\langle[V\Theta]_l\rangle,
\]
with divergence taken row by row in the first expression.
\item All $\sigma_l(0)$ and $h_l(0)$ vanish.
The only initial temperature increment is $N^{-1}\epsilon\chi\psi$.
The velocity at time zero changes by $\sum_l N^{-2-l}v_l(0)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The principal terms of \eqref{eq:residual-eqs} are
$(|k|^2\Sigma_{zz})_t=k_1\Theta_z$ and $\Theta_t=\beta\Sigma_z$.
At order $l$, applying $Q$ and the zero-mean primitive gives the stated
forced system. A mean in its source has index at most $l-1$ since it
enters \eqref{eq:relvel} or $\Theta$ with an extra $N^{-1}$. Averaging
the conservative momentum and temperature equations eliminates fast
derivatives and gives the two fluxes by the Piola identity. Their
linearized equations are inverted by \eqref{eq:recover}. Induction
in \eqref{eq:relvort} at $t=0$ now gives $\sigma_l(0)=0$.
\end{proof}

\subsection{Amplitude and deformation estimates}
In $\|f\|_{s;W}$ divide each independent derivative by
$W(t,y)=\epsilon B_1(t,y)>0$ before taking its supremum on
$\operatorname{supp}\chi$. The restriction is used only for functions
supported there.
\begin{lemma}[Weighted propagation]\label{lem:weighted}
Under \eqref{eq:budget-traj}, let $C_*$ be the bound in
Lemma~\ref{lem:compare}. If
$[\beta/|k|^2]_s+[k_1]_s\le(4C_*T)^{-1}$, the solution with zero data of
$(\vartheta,Y)_t=(\beta Y/|k|^2,k_1\vartheta)+S$ satisfies
$\|(\vartheta,Y)\|_{s;W}\le2C_*T\|S\|_{s;W}$. The solution with initial data $(1,0)$
satisfies $\|(B_1,A_1)\|_{s;B_1}\le2C_*$ and
$|\partial_i\log B_1|\le2C_*/s$.
\end{lemma}
\begin{proof}
The propagator from $s_0$ to $t$ has norm at most
$C_*B_1(t)/B_1(s_0)$, so Duhamel's formula gives the pointwise bound.
Apply it to the independent derivatives and absorb the positive-order
coefficient terms by Lemma~\ref{lem:gevrey}. The derivative-free
initial value contributes at most $C_*$ to the estimate for unit data.
\end{proof}
In every oscillatory source at least one factor is oscillatory. It
retains the weight $W$, and all other factors can be estimated in the
ordinary norm whenever $W$ is bounded. Thus the repeated use of
Duhamel's formula costs only the single growth factor already present
in the wave.

\begin{lemma}[Change of labels]\label{lem:deformation}\label{lem:flows}
Use a common radius $s\le1$ and suppose $K\ge1$ bounds
$T,s^{-1},|n|,\|F\|_s$ and the norms of
\[
 V,\qquad \widetilde V/R,\qquad
 \mu^{-1}\bigl(V-n^\perp\epsilon\chi A_1\psi/|k|^2\bigr).
\]
If $\mu K^4\le c_\sigma$, the change of labels has size $O(TK/N)$,
and on a fixed fraction of the radius
\[
 D_+X_+=F\bigl(I+c\psi'(z)n^\perp\otimes n\bigr)+O(\mu K^C),
 \qquad c=\epsilon\chi\int_0^t A_1/|k|^2\,\rmd s .
\]
All leading quantities are evaluated at the original labels.
\end{lemma}
\begin{proof}
Write $X_+=X(t,a+\Delta a)$, with the translated phases implicit.
The relative label solves $\Delta a(0)=0$ and
\[
 \partial_t\Delta a=N^{-1}V\bigl(t,a+\Delta a,
       (z_i+M_i\cdot\Delta a)_{i\le j},z+Nn\cdot\Delta a\bigr).
\]
The velocities in independent variables are therefore $V/N$,
$M_i\cdot V/N$ and $n\cdot\widetilde V/N$.
The sum of their sizes divided by $s$, integrated up to $T$, is at most
$T\mu K(1+|n|)/s\le2\mu K^4$. For a real periodic shift $h$ of the independent variables,
the chain rule gives
\[
 \|g\circ(I+h)\|_u\le\|g\|_s
 \quad\text{if}\quad u+\sum_k[h_k]_u\le s .
\]
Indeed for a partition of $m$ derivatives into $q$ blocks of sizes
$m_1,\ldots,m_q$, $q!\prod m_k!\le m!$. After division by $(m!)^\sigma$
each term is bounded by the corresponding coefficient in ordinary
power-series composition. An identity derivative costs $u$ and picks
one coordinate. The shift derivatives cost $\sum_k[h_k]_u$. The
zeroth-order bound holds for every real shift. On $u=s/4$, integration
along the segment between shifts of norm at most $s/8$ therefore gives
a Lipschitz bound $C_\sigma s^{-1}\|g\|_s\sum_k\|h_k-\tilde h_k\|_u$,
using Lemma~\ref{lem:gevrey} for $\nabla g$ on half the radius.
The integrated independent velocity has sum of norms at most
$2s\mu K^4$. Hence its integral equation is a contraction on the
ball of shifts of norm $s/8$ for sufficiently small $\mu K^4$.
Each component has at most its own integrated velocity norm there.
This proves the composition bound uniformly in the number of phases
and in the terminal time, also for the backward flow.

Finally $D_+\Delta a=D\Delta a+N\partial_z\Delta a\otimes n$.
The old derivative costs $O(R/N)$ times the radius factors.
Differentiating $N\Delta a=\int V$ and replacing the moving variables
by the initial ones gives
$N\partial_z\Delta a=c\psi' n^\perp+O(\mu K^C)$. The chain rule gives
the claimed deformation. By \eqref{eq:amp},
$c=(B(t)-B(0))/\beta$ when $\beta\ne0$.
\end{proof}

\subsection{The uniform estimate for one wave}
\begin{prop}[One periodic wave]\label{prop:realize}
Fix $m\ge5$ and $\sigma>1$. For $T\le T_0$, assume the following on
every parent fiber for some $M\ge 2+T_0+T^{-1}$ and $0<r\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item
$\|F^{\pm1}\|_r+\|D\theta_0\|_r+\|\omega(0)\|_r\le M$.
\item
$Nn\in\bZ^2$, $|n|+|n|^{-1}+\sup|k|^{-1}\le M$,
$\psi$ is a profile of Lemma~\ref{lem:onesided} of degree at most $M$,
and $\chi$ is an even product cutoff of Lemma~\ref{lem:cutoff} of
width at least $r/M$. On its support
$\epsilon(|k|B_1+|A_1|)\le M$.
\item
The parent satisfies \eqref{eq:budget}, and the updates \eqref{eq:updates}
satisfy it with upper bound $1/8-1/M$.
\end{enumerate}
Write $d=j+3$ and set
\[
 H=2+j+M+\log(2+NR/r),\qquad U_l=[C H d(l+3)/r]^{Cd}.
\]
There are fixed constants $C\ge 2$, $C_0\ge 4C+4$, depending only on
$m,\sigma$, for which the following holds whenever $J\ge C_0$ and
\begin{equation}\label{eq:ratio}
 \mu U_{2J+4}^{C_0}\le\tfrac12,\qquad
 N^{C_0}(H/r)^{C_0}\mu^{J/4}\le H^{-C_0}.
\end{equation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{item:real-exact}
There is an exact flow on each fiber with initial temperature
$\theta_0+N^{-1}\epsilon\chi\psi$. It is odd on the untranslated fiber
if the parent velocity and temperature are odd.
\item
At radius $r/H^C$, the material norms of $F_+^{\pm1}$,
$\nabla u_+,\nabla\theta_+,\nabla^2p_+$, and the initial norms of
$D_+\theta_+(0),\omega_+(0)$ are at most $H^C$.
\item\label{item:real-error}
At the same radius the errors in the four updates \eqref{eq:updates}
are at most $\mu U_1^C$.
\item\label{item:real-initial}
Let $X^a$ be the flow of the profiles through order $J$, with the
translation restoring their fiber mean acceleration. For $q=0,1,2$,
\begin{equation}\label{eq:newton-path-trace}
 \|\partial_t^q(X_+-X^a)\|_{r/H^C}
       \le [N(H/r)]^C\mu^{J/4}.
\end{equation}
Writing $b_\theta$ for the fiber mean of $N^{-1}\epsilon\chi\psi$, one has
\[
 u_+(0)-u(0)=\sum_{l=0}^J N^{-2-l}v_l(0)-\tfrac12 T b_\theta\bfe_2+e^u .
\]
Only the old angles occur in the sum. The error satisfies
\[
 \|e^u\|_{r/H^C}\le N^C(H/r)^C\mu^{J/4}.
\]
On the odd fiber $b_\theta=0$.
\end{enumerate}
\end{prop}

\begin{proof}
On each parent fiber pass to the frame
$h(t):=t\overline{u(0)}+t^2\overline{\theta_0}\bfe_2/2$.
The fields $u(t,x+h)-h'$ and
$\theta(t,x+h)-\overline{\theta_0}$ solve the same equations
and have zero mean. Their flow $X-h$ has zero mean displacement
from the identity. The shifts have zero physical derivative, so all
four increments are invariant. We restore these means at the end.

Corollary~\ref{cor:parent} and Lemma~\ref{lem:gevrey} bound the
parent coefficients and $|k|^{-2}$ by $H^C$ at radius $r/H^C$.
Coercivity follows from Lemma~\ref{lem:coercive}. Decreasing the
radius by a fixed power of $H$ gives the coefficient smallness in
Lemmas~\ref{lem:gevrey-inverse} and~\ref{lem:weighted}. The cutoff
and profile have bounded norms at radii $cr/M$ and $c/M$.
Write $s\ge r/H^C$ for the common radius, increasing the fixed
exponent $C$ to allow subsequent fixed reductions.

\emph{Coefficient bounds.}
Divide $(\sigma_l,\vartheta_l,Y_l)$ by $R^l$ and $(v_l,h_l)$
by $R^{l+1}$. In the resulting recurrence the expansion parameter is
$\mu=R/N$ and every slow derivative of a profile is $D/R$.
For example the $N^{-2}\operatorname{curl}v$ term in
\eqref{eq:relvort} uses one slow derivative of a mean coefficient.
The divergence of each angular mean flux uses one more slow derivative
than the corresponding product.

Assign degree $2l+1$ to the normalized oscillatory profiles and $2l+2$
to the normalized means. In the two fluxes at order $l$ the degrees
of the factors add to at most $2l+2$. In the oscillatory source the
potentially largest sum is the product of a mean $v_a$ and a fast
derivative at order $b$, where $a+b=l-1$. Its degree is
$(2a+2)+(2b+1)=2l+1$. The other products have no larger degree.
Linear lower-order inputs have strictly smaller degree. The algebraic
recovery of $\sigma_l$ from $Y_l$ and the solve for each pair are
counted as fixed operations at the same node. In a tree obtained by
substitution the number of leaves plus the number of unary nodes is
at most the root degree, since a unary node loses at least one degree and
a binary node distributes its degree between its children. There is
one fewer binary node than leaves. Thus a term of order $l$ uses at
most $C(l+1)$ operations. The choices of input orders and summands at
each node give at most $[C(l+3)]^{C(l+1)}$ terms.

Allocate a loss $s/[C(l+1)]$ per operation, with total loss at most
$s/2$ along every branch. By Lemma~\ref{lem:gevrey}, a derivative
$D/R$ or $\partial_z$ costs $[C(l+1)/s]^\sigma$.
A product, angular mean or normalized fast primitive costs a fixed
factor. For a nonzero oscillatory source at least one input carries
$W=\epsilon B_1$ on the cutoff support. Estimate the remaining inputs
in the ordinary norm, using $\sup_{\supp\chi}W\le M^2$.
Lemma~\ref{lem:weighted} then preserves the weight. For a mean solve
use \eqref{eq:recover} and Lemma~\ref{lem:gevrey-inverse} in fiber
$L^2$. Integrating in the fiber parameter also bounds the full
$L^2$ norm for normalized measure in the independent variables.
Lemma~\ref{lem:fibers}\ref{item:fib-embed} gives the supremum estimate
at the allocated loss. Thus the cost of any one operation is at most
$[CH^Cd(l+3)/r]^{Cd}$. Multiplying the costs and increasing the
fixed constant in $U_l$ gives
\begin{equation}\label{eq:tree}
 \begin{aligned}
 \|(\sigma_l,\vartheta_l,Y_l)\|_{s/2;W}&\le R^l U_l^{l+1},&
 \|(v_l,h_l)\|_{s/2}&\le R^{l+1}U_l^{l+1}.
 \end{aligned}
\end{equation}
The same estimates hold for one material time derivative. For
$v_l\circ X=Fw_t$ use the $C_tL^2$ force estimate for $w_{tt}$ in
Lemma~\ref{lem:gevrey-inverse}, since all mean forces are continuous
in time. Differentiating the oscillatory amplitude equations or the
algebraic recovery costs a fixed number of additional operations.

\emph{The residual and its mean.}
Truncate all four series at $J$. The resulting velocity is exactly
solenoidal. The nonzero angular modes of the vorticity and scalar
defects vanish through order $J$ by Lemma~\ref{lem:expansion}.
For the zero angular mode, average the momentum and temperature
equations before taking curl. The only nonlinear sources left are
the two flux divergences of that lemma. The lower-order mean momentum
defect is a slow pressure gradient and has zero curl. Angular averaging
commutes with physical curl on the mean since $F$ is independent of $z$
and an averaged $\partial_z$ vanishes. This proves cancellation in
both scalar defects, including the angular mean.

Each surviving product has order $J<l\le 2J+4$ in the normalized
expansion, up to the fixed derivative that takes curl. Including the final product and derivatives in the tree gives
$\mu^l U_l^{l+1}\le\mu^{(3l-1)/4}$ by \eqref{eq:ratio}.
Summing from $l=J+1$ gives $O(\mu^{3J/4})$, apart from fixed
physical derivatives.
For estimates after adding the new angle these derivatives use
$R_+=R+N|n|\le N(1+M)$. At a fixed fraction of the radius each
therefore costs $N(H/r)^C$.

On every physical torus the scalar mean force for $h_l$ is a divergence, so $\overline{h_l}=0$ and $\overline{v_l}$ is constant in time.
As $Y\circ X^{-1}$ is solenoidal,
$\int(\nabla u)(Y\circ X^{-1})\,\rmd x=0$. Integrating
$Y_t=v_l\circ X+(\nabla u\circ X)Y$ between its zero endpoint
values gives $\overline{v_l}=0$. The stream-function velocity has
zero physical mean as well. Write
$b_\theta=\overline{N^{-1}\epsilon\chi\psi}$, where the overline
is taken on each physical fiber. Translate the approximate path by
$b_\theta t(t-T)\bfe_2/2$, its Eulerian fields by the same translation,
and add the translation velocity to the velocity field. This fixes
both endpoints and gives the prescribed mean acceleration.
Fiber averaging commutes with independent derivatives, so
$\|b_\theta\|\le N^{-1}H^C$ on this radius.
The shift is constant on each physical fiber and vanishes on the odd
fiber. Thus $D_+$ annihilates the shift and its time derivatives.

Choose $p^a$ with zero mean by
$\Delta p^a=\partial_2\theta^a-\tr((\nabla u^a)^2)$.
Let $S$ be the scalar transport defect and $E$ the momentum defect
using this pressure and $\theta^a$. Then
$\Div E=0$, $\operatorname{curl}E$ is the vorticity defect, and,
in the centered frame,
$\overline E=(b_\theta-\overline{\theta^a})\bfe_2
=-\bfe_2\int_0^t\overline S\,\rmd s$.
Indeed $\overline{\theta^a(0)}=b_\theta$ and $\rmd\overline{\theta^a}/\rmd t=\overline S$ by incompressibility.
Before translating, apply Lemma~\ref{lem:divcurl} in parent
coordinates, with $R_+$, to recover the gradient of the mean-free
defect. Translating the reference path along with the field preserves this
pullback. On each fiber, Poincar\'e's inequality recovers the
mean-free value from its label gradient. It also applies to each
independent derivative, which commutes with the fiber mean.

For the change from parent to approximate particle labels,
\eqref{eq:tree} gives
$V= n^\perp\partial_z\sigma_0+O(\mu U_1^C)$ and
$\|\widetilde V/R\|\le U_1^C$ on a fixed smaller radius.
Indeed order one costs $\mu U_1^C$, and the sum for $l\ge2$
is bounded by a geometric series using $U_l\le\mu^{-1/4}$.
Lemma~\ref{lem:deformation} applies with $K\le U_1^C$ by the
first inequality of \eqref{eq:ratio}. Composition on a fixed
smaller radius is bounded there by the majorant in that lemma.
Transport of the scalar defect gives
$\theta^a\circ X^a-\theta^a(0)=\int_0^t S\circ X^a\,\rmd s$.
Together these estimates yield
\[
 |\mathcal R(X^a,p^a\circ X^a)|_{s',m}
 \le [N(H/r)]^C\mu^{J/2},\qquad s'\ge r/H^C .
\]
The fixed number of physical derivatives in the residual costs
$[N(H/r)]^C$.

\emph{Principal fields and correction.}
One fast derivative cancels $N^{-1}$ in the leading velocity and
temperature, whereas a slow derivative leaves $R/N$. This yields the
two gradient updates with error $O(\mu U_1^C)$, and
Lemma~\ref{lem:deformation} gives the update of $F$. To compare
pressures, subtract from $p^a$ the translated parent pressure and the
scalar trial potential with expression $N^{-2}q\Psi(z)/|k|^2$ in parent
coordinates. Its Hessian has principal part
$q\psi'(z)\widehat{k}\otimes\widehat{k}$. Every other term has at least one slow
derivative in place of a fast derivative and is $O(\mu U_1^C)$.
In the pressure equation the term quadratic in the leading wave
gradient vanishes since $(\widehat{k}^\perp\otimes\widehat{k})^2=0$. The
cross term with $\nabla u$ gives the second term in $q$ in
\eqref{eq:wave}. Thus the Laplacian of the difference of the three
potentials is $O(\mu U_1^C)$. Its gradient has zero curl, so
Lemma~\ref{lem:divcurl} bounds the full Hessian difference, allowing
the logarithmic cost in the exponent of $U_1$. The label changes have the same error.
The inverse deformation is controlled by its adjugate in two
dimensions.

The error in the budget \eqref{eq:budget} is at most
$(T_0^2+T_0)O(\mu U_1^C)$. Since $M\le H$, $T_0^2+T_0\le2H^2$ and
$\mu U_1^C\le (2U_{2J+4}^{C_0-C})^{-1}$, it is smaller than the
margin $1/M$. Lemma~\ref{lem:coercive} therefore applies to $X^a$.
The weighted amplitude estimate, the pointwise amplitude bounds on
the cutoff support, and the cutoff and profile estimates give $H^C$
bounds for the leading fields at the common reduced radius.
The errors there are bounded by $\mu U_1^C\le1$. Together these bounds control
$F^a,(F^a)^{-1},F^a_t=(\nabla u^a)F^a$ and the blocks in
\eqref{eq:form-coeff} by $H^C$ at radius $r/H^C$. The same polynomial bounds control the reciprocal
coercivity constant and the inverse of $(F^a)^TF^a$. Reducing the
radius by a further power of $H$ gives the coefficient smallness
in Lemma~\ref{lem:gevrey-inverse}.

The time derivatives of the two upper blocks are controlled since
\[
 F^a_{tt}=\bfe_2\otimes D_+\theta_+(0)-\Pi^a F^a
                +D_+\mathcal R(X^a,p^a\circ X^a).
\]
The last term is bounded by $[N(H/r)]^C\mu^{J/2}$ and hence by one
under \eqref{eq:ratio}. In every div--curl estimate one can take $p\le CH$ since
$R_+\le N(1+M)$ and the input radius is $r/H^C$.
Thus each of the finitely many radius reductions outside the trees
costs a fixed power of $H$.

In the centered frame the physical mean of $X^a-a$ equals
$b_\theta t(t-T)\bfe_2/2$, with the corresponding expressions for
its time derivatives. The material pressure and pulled-back pressure
gradient have zero fiber mean because $X^a$ preserves volume.
Their physical label derivatives are $(F^a)^T(\nabla p^a\circ X^a)$
and $\Pi^a F^a$, respectively. Apply the fiber Poincar\'e inequality
also to each independent derivative. The bounds for $F^a$, its two
time derivatives and $D_+\theta_+(0)$ therefore give all the
zeroth-order terms of the Newton norm. On a fixed smaller radius
each of the $m$ physical derivatives costs at most
$R_+(H/r)^C$. Thus the parameter $P$ of
Proposition~\ref{prop:newton} is at most $[N(H/r)]^C$.
The corrected gradients and pressure Hessian are recovered from
$F_tF^{-1}$, $F^{-T}D_+\theta_+(0)$ and
$D_+(F^{-T}D_+p)F^{-1}$ with $p$ material. Their differences from
the corresponding approximate quantities cost a fixed polynomial
in $P$ times the Newton correction, using $m\ge5$ and the transported
scalar defect above. Increasing $C_0$ in \eqref{eq:ratio} absorbs
this polynomial and makes each difference $O(\mu)$. This proves
\ref{item:real-exact}--\ref{item:real-error}.

The Newton bound in $C_tH^m$ gives \eqref{eq:newton-path-trace}
by Sobolev embedding on each fiber and for each independent derivative.
On half the radius one more physical derivative costs $R_+(H/r)^C$.
All oscillatory velocity coefficients vanish at time zero by
Lemma~\ref{lem:expansion}, leaving the stated means and
$e^u=\partial_t(X_+-X^a)(0)$.
\end{proof}

\section{The periodic cascade}
We prove the return and earlier-time estimates in
Proposition~\ref{prop:step}\ref{item:stage-return}--\ref{item:stage-earlier}.
Take the base shear of Lemma~\ref{lem:base} and the gradient magnitudes
in \eqref{eq:gradients}. For the successive wave frequencies take
\begin{equation}\label{eq:frequencies}
 \log N_*=(\log G_0)^2,\qquad
 N_i=\lceil N_*^{(6/5)^i}\rceil\quad(i\ge1).
\end{equation}
Scale time at the $j$th return by
\begin{equation}\label{eq:window}
 \gamma_j(t):=\delta_j\sqrt{G_j\,\nu_j\cdot\bfe_2}\,(t-t_j),
 \qquad I_j:=[t_j,T_j],\qquad \gamma_j(T_j)=3 .
\end{equation}
Proposition~\ref{prop:return} places the next return near $\gamma_j=2$.

\subsection{Induction hypotheses}
Stage $j$ consists of the base shear and $j$ periodic waves. Its
flow and deformation are $X_j$ and $F_j$. The independent phases
$z_i$ restrict on a translated fiber to $M_i\cdot a+\zeta_i$, where
$M_i=N_i n_i\in\bZ^2$. The physical solution has $\zeta=0$. At time zero
the $(j+1)$st stage adds the temperature
\begin{equation}\label{eq:incident}
 N_{j+1}^{-1}\epsilon_{j+1}\,
 \chi_{j+1}(a,z_1,\dots,z_j)\,\psi_{j+1}(z_{j+1}) .
\end{equation}
Here $\chi_{j+1}$ is even, equals one near zero and is supported where
the earlier cutoffs equal one. The odd profile $\psi_{j+1}$ is given by
Lemma~\ref{lem:onesided}. The material covector $n_{j+1}$ is chosen so
that $F_j(t_j,0)^{-T}n_{j+1}$ is nearly horizontal. Set $R_j=1+\sum_{i\le j}|M_i|$ and use expansion order $J_*+i$ at stage $i$.

For the following suprema take all times in $[0,T_j]$, particles and
phase translations. Write $K_j=1+\sup(|F_j|+|F_j^{-1}|)$ and
$W_j=1+\sup(|\nabla u_j|+|\nabla^2p_j|^{1/2})$. The constants and
polynomial bounds in the following hypotheses are uniform in $j$.
\begin{enumerate}[label=\textup{(H\arabic*)},ref=\textup{(H\arabic*)}]
\item\label{hyp:origin} \emph{Central trajectory.} At the origin the wave amplitudes on parent $i-1$
satisfy $A_i(t_i)=0$, $(B_i k_i)(t_i)=-G_i\nu_i$,
$1.9\le \gamma_{i-1}(t_i)\le2.1$ and
$2/5\le\delta_i/\delta_{i-1}\le3/5$ for $1\le i\le j$.
The invariants $\beta_i=-\nabla\theta_{i-1}(0,0)\cdot n_i^\perp$
satisfy $G_{i-1}/2\le\beta_i\le2G_{i-1}$ and
$c\le|n_i|\le C\beta_i$. On $I_i$ the parent gradients at the origin
satisfy $|\nabla u_{i-1}|\le C\sqrt{G_{i-1}}$ and
$|\nabla\theta_{i-1}|\le CG_{i-1}$.
\item\label{hyp:global} \emph{Uniform bounds.} Stage $j$ is exact on $[0,T_{j-1}]$, with
$T_{-1}=T_0$, and is odd on the zero translation. On $[0,T_j]$,
\[
 \sup|\nabla\theta_j|\le CG_j,\qquad
 b_j\le 1/16+\sum_{i=0}^{j-1}2^{-i-6}.
\]
Each of $K_j$ and $W_j$ is bounded by a fixed power of $G_j$.
At a radius $\rho_j$ whose reciprocal is polynomial in $G_j$,
the independent-variable norms of $F_j^{\pm1},\nabla u_j,
\nabla\theta_j,\nabla^2p_j$ in material coordinates and of
$\nabla\theta_j(0),\omega_j(0)$ are also polynomial in $G_j$.
\item\label{hyp:accuracy} \emph{Approximation error.} For $1\le i\le j$, on $[0,T_{i-1}]$ the
differences between $F_i,\nabla u_i,\nabla\theta_i,\nabla^2p_i$ and
their respective leading expressions in \eqref{eq:updates} have norm
at most $N_i^{-1/8}$ at radius $\rho_i$.
\end{enumerate}

The base shear satisfies \ref{hyp:origin}--\ref{hyp:accuracy} with $j=0$.
Shrink the base radius once so that the positive-order parts of its
stored Gevrey norms are at most one, by Lemma~\ref{lem:gevrey}.
We impose the same normalization after each step.
Suppose these hypotheses hold through stage $j$. We also carry
the following estimate on the support of each wave cutoff. For the
wave added to stage $j$ the required bound is
\begin{equation}\label{eq:cutoff-gain}
 \sup_{t\le t_j+G_j^{-1/2}}|Bk|
       \le CG_{j+1}e^{-c/\sqrt{\delta_j}},\qquad
 \sup_{t\le T_j}|Bk|\le CG_{j+1}.
\end{equation}
Assuming the corresponding bounds at earlier stages, we construct
\eqref{eq:incident}, obtain \eqref{eq:cutoff-gain}, and verify
\ref{hyp:origin}--\ref{hyp:accuracy} for stage $j+1$ with the same
constants. All choices of constants and of the initial expansion order
$J_*$ are uniform in $j$.

\subsection{The next return}
Write $N=N_{j+1}$ and $R=R_j$. Three comparisons govern the induction.
For fixed $C$ the scale definitions give
\begin{equation}\label{eq:cascade-scales}
 \begin{gathered}
 (j+3)^C\log G_{j+1}=o(\log N),\qquad
 \log N=o(\delta_j^{-1/2}),\\
 (G_{j-1}/G_j)^{1/2}+N_j^{-1/8}\le\delta_j^{20}\qquad(j\ge1).
 \end{gathered}
\end{equation}
Indeed the exponential bases in the first two comparisons are
$11/10<6/5<\sqrt{5/3}$. For the third use
$\delta_j\ge(2/5)^j\delta_0$ and
$G_j/G_{j-1}=G_{j-1}^{1/10}$. The little-oh bounds hold uniformly as
$\delta_0\downarrow0$, and also as $j\to\infty$ with $\delta_0$ fixed.
By the covector bounds in \ref{hyp:origin},
$R_j=N_j^{1+o(1)}$ for $j\ge1$, while $R_0=1$. In particular
$R/N\le N^{-1/6+o(1)}$.

Round $NF_j(t_j,0)^T\bfe_1$ to the nearest lattice point $M_{j+1}$
and set $n=M_{j+1}/N$. By \eqref{eq:cascade-scales} and the polynomial
bound on $K_j$, the rounding error satisfies
$|k(t_j,0)-\bfe_1|\le CK_j/N\le\delta_j^{10}$.
For $j=0$ the central shear is exact. For $j\ge1$ apply
Lemma~\ref{lem:retire} to wave $j$ with
$\eta\lesssim(G_{j-1}/G_j)^{1/2}$.
The normalized error from the shear on $I_j$ is at most
$C\eta/\delta_j^2+N_j^{-1/8}\le\delta_j^{10}$.
The history before $t_j$ is controlled by \eqref{eq:budget}, since
\[
 G_j^{-1/2}\left(|\nabla u_j(0,0)|
      +\int_0^{T_j}\lambda^+_{\max}(\nabla^2p_j(t,0))\,\rmd t\right)
 \le \frac{2b_j}{T_0\sqrt{G_j}}\le \delta_j .
\]
Thus Proposition~\ref{prop:return} gives the next return $t_{j+1}$,
with $\gamma_j(t_{j+1})=2+o(1)$ and
$\delta_{j+1}/\delta_j=1/2+o(1)$.
Since $\gamma_j(t_{j+1})\le2.1$, the return leaves at least $0.3|I_j|$ in the current window, while
$|I_{j+1}|/|I_j|=O((G_j/G_{j+1})^{1/2})$. Hence $I_{j+1}\subset I_j$.
For the unit incident solution write $d_1=|k|B_1$ and take
$\epsilon_{j+1}=G_{j+1}/d_1(t_{j+1},0)$.
This fixes $B k=-G_{j+1}\nu_{j+1}$ at the return. At the origin
$\epsilon_{j+1}d_1\lesssim G_{j+1}$ throughout the window, with
the extra factor $e^{-c\delta_j^{-1/2}}$ before $t_j+G_j^{-1/2}$.

\begin{lemma}[Incident covectors]\label{lem:covectors}
At the next stage,
$G_j/2\le\beta_{j+1}\le2G_j$ and $c\le|n_{j+1}|\le C\beta_{j+1}$.
\end{lemma}
\begin{proof}
For $n_1=\bfe_1$ we have $\beta_1=G_0\nu_0\cdot\bfe_2$.
For $j\ge1$, expand $F_{j-1}(t_j,0)^T\bfe_1$ in the basis
$n_j,\nabla\theta_{j-1}(0,0)$. The determinant of this basis is
$-\beta_j$. Since $\det F_{j-1}=1$, the two numerators in the
basis expansion are $-\partial_2\theta_{j-1}(t_j,0)$ and
$k_{j,2}(t_j,0)$ when the denominator is $\beta_j$.
The deformation update \eqref{eq:updates} and rounding now give
\[
 n_{j+1}
 =\bigl(G_j\nu_{j,2}-\partial_2\theta_{j-1}(t_j,0)\bigr)
       \frac{n_j}{\beta_j}
   +k_{j,2}(t_j,0)\frac{\nabla\theta_j(0,0)}{\beta_j}+e_j ,
\]
where $|e_j|\lesssim K_{j-1}N_j^{-1/8}+N_{j+1}^{-1}$.
Here we used $-B_j(t_j)k_{j,2}(t_j,0)=G_j\nu_{j,2}$ and
$\nabla\theta_j(0,0)=\nabla\theta_{j-1}(0,0)+B_j(0)n_j$.
Taking the negative determinant with $\nabla\theta_j(0,0)$ yields
\[
 \beta_{j+1}=G_j\nu_{j,2}-\partial_2\theta_{j-1}(t_j,0)+O(G_0|e_j|),
\]
since the early bounds give $|\nabla\theta_j(0,0)|\le3G_0$.
The old gradient is $O(G_{j-1})$, so the claimed bounds for
$\beta_{j+1}$ and the lower bound for $|n_{j+1}|$ follow.
In the recurrence for $n_{j+1}/\beta_{j+1}$ the multiplier of
$n_j/\beta_j$ is $1+O(G_0|e_j|/G_j)$. The additive error is at most
\[
 C\frac{G_0}{\delta_{j-1}G_{j-1}G_j}+C\frac{|e_j|}{G_j},
\]
because $|k_{j,2}(t_j,0)|\lesssim\delta_{j-1}^{-1}$.
Both errors are summable by \eqref{eq:cascade-scales}, which proves the upper bound.
\end{proof}

\subsection{Localization and the pressure bound}
Let $\sigma_j=2^{-j-9}T_0^{-2}$. Take the product cutoff of
Lemma~\ref{lem:cutoff} in $a,z_1,\dots,z_j$ with width
\[
 \ell=\frac{\rho_j\min(1,\sigma_j)}{(j+2)G_{j+1}^C}.
\]
Reduce each new radius below one fourth of its cutoff width.
The supports are then nested inside the regions where all earlier cutoffs
are one. Use the stored parent fields at $\rho_j$. Lemma~\ref{lem:gevrey}
bounds $k=F_j^{-T}n$, $|k|^{-2}$ and the coefficients in
\eqref{eq:amp} on a radius $\rho_j/G_{j+1}^C$, using the real
lower bound $|k|\ge |n|/K_j$. Lemma~\ref{lem:weighted} then bounds
the independent derivatives of $\log B_1$ and the parent coefficients
by $G_{j+1}^{C'}/\rho_j$. The relative derivative bound for $d_1$ first gives
$d_1(t,\cdot)/d_1(t,0)\in[1/2,2]$ throughout the support. The central
amplitude estimate then gives $\rho_j\sup|\partial_{a,z}q^\circ|\le G_{j+1}^C$ on this
support, where $q^\circ$ is the pressure
increment for $(\epsilon_{j+1}A_1,\epsilon_{j+1}B_1)$ before cutoff.
Taking $C$ larger gives $|q^\circ(t,\cdot)-q^\circ(t,0)|\le\sigma_j$, and the
local invariant $\beta=-\nabla\theta_j(0)\cdot n^\perp$
satisfies $\beta_{j+1}/2\le\beta\le2\beta_{j+1}$. This gives both amplitude bounds in
\eqref{eq:cutoff-gain}.

Write $d=|k|B$ for the cut amplitude. On its positive set $|k|\gtrsim1$
by the invariant and $|k|\lesssim K_j\beta_{j+1}$ by
Lemma~\ref{lem:covectors}. From \eqref{eq:transverse} the logarithmic slope
$h=d'/d$ solves $h'+h^2\le C W_j^2$ and $|h(0)|\le W_j$.
Lemma~\ref{lem:compare} bounds its negative part by
$C(|\nabla u_j(0)|+T_j\sup\lambda^+_{\max})\lesssim W_j$,
using both $\sup\lambda^+_{\max}\le W_j^2$ and
$T_0^2\sup\lambda^+_{\max}\le1/8$. Consequently
\begin{equation}\label{eq:amplitudes}
 |A|\lesssim d K_j W_j,\qquad |q|\lesssim d K_j W_j^2,\qquad
 |c|\,|n|^2\lesssim G_jG_{j+1}.
\end{equation}
The first inequality follows from $A=|k|^2(d/|k|)'/\beta$ and the last
from $\beta c=B(t)-B(0)$. The same amplitude estimates hold without the
cutoff on its support.

Use the Fej\'er profile of Lemma~\ref{lem:onesided} of degree
$D_j=\lceil G_{j+1}^C/\sigma_j\rceil$. Before $t_j+G_j^{-1/2}$
the gain bounds $|q^\circ|\le\sigma_j$. Afterwards
$q^\circ(t,0)\le0$ by Proposition~\ref{prop:return}, so $q=\chi q^\circ\le\sigma_j$.
Since $-1/D_j\le\psi'\le1$, the positive part of $\psi'q$ is at most
$\sigma_j+|q|/D_j\le2\sigma_j$. The leading pressure update therefore
adds at most $2T_0^2\sigma_j$ to \eqref{eq:budget}. Its leading velocity
gradient at time zero equals the parent's, since $A(0)=0$. This verifies
the pressure margin needed for Proposition~\ref{prop:realize} before
constructing the new stage.

\subsection{Closing the induction}\label{sec:orders}
Apply Proposition~\ref{prop:realize} with $m=5$, $r=\rho_j$ and $T=T_j$.
On every fiber $|F_j^{-T}n|\ge |n|/\|F_j\|_\infty\ge c/K_j$ by
Lemma~\ref{lem:covectors}. The preceding bounds, $r/\ell$, the degree
$D_j$ and the inverse pressure margin admit $M\le G_{j+1}^C$. Hence
$H\le G_{j+1}^C$ and, for $J=J_*+j+1$,
\[
 \log U_{2J+4}\lesssim (j+3)(\log G_{j+1}+\log(J+3))=o(\log N).
\]
Since $\mu=R/N\le N^{-1/6+o(1)}$, the first inequality of
\eqref{eq:ratio} follows. To check the second, take $\delta_0$
sufficiently small that $\mu\le N^{-1/7}$ uniformly. The prefactors
$N^{C_0}(H/r)^{C_0}H^{C_0}$ are bounded by $N^{C_1}$ for a fixed $C_1$.
Choosing $J_*>28(C_1+3)$ gives
\[
 N^{C_1}\mu^{J/4}\le N^{-3-(j+1)/28}.
\]
The four approximation errors are therefore at most
$\mu U_1^C\le N^{-1/6+o(1)}\le N^{-1/8}$.
Since $A(0)=0$, the leading velocity gradient at time zero
equals the parent's. The exact budget thus increases by at most
$2T_0^2\sigma_j+(T_0^2+T_0)N^{-1/8}\le2^{-j-6}$.
This pressure bound holds throughout the construction interval $[0,T_j]$
for stage $j+1$, including the part beyond $T_{j+1}$.

From \eqref{eq:updates} and \eqref{eq:amplitudes},
\[
 K_{j+1}\le (1+CG_jG_{j+1})K_j+1,\qquad
 W_{j+1}\le C(1+G_{j+1})(1+K_j)W_j+1 ,
\]
and $\sup|\nabla\theta_{j+1}|\le\sup|\nabla\theta_j|+CG_{j+1}+1$.
Taking logarithms in the first recurrence and using
$\sum_{i=0}^j\log G_i\le 11\log G_j$ gives $\log K_j\lesssim\log G_j$.
Substitution in the second recurrence and the same summation give
$\log W_j\lesssim\log G_j$. In particular the pressure Hessian is
polynomially bounded in $G_j$ at each stage. To obtain the same kind of
bound for the full Gevrey norms, reduce the positive-order part to at
most one by shrinking the radius below $r/H^C$ and $\ell/4$, using
Lemma~\ref{lem:gevrey}\ref{item:gev-positive}.
Take $\rho_{j+1}$ to be the smaller of $\ell/4$ and
$c\rho_j H^{-2C}$, increasing the fixed $C$ if necessary. The
positive-order norms are then at most one. Thus the norms used in
choosing $M$ at the next step depend polynomially on the real bounds
just proved, with an exponent independent of the radius.
Write $L_j=\log(1/\rho_j)$ and $g_j=\log G_j$. Since
$\rho_j/\ell\le[2^jG_{j+1}(1+T_0^2)]^C$ and
$\log\log(2+NR)=O(1+j+\log\log G_0)$, the stated choice gives
\[
 L_{j+1}\le L_j+C\bigl(g_{j+1}+j+1+\log(1+L_j)\bigr)
       \le \tfrac{21}{20} L_j+C' g_{j+1}.
\]
Here $C\log(1+x)\le x/20+C''$ for $x\ge0$. Since
$g_{j+1}=11g_j/10$, division by $g_{j+1}$ gives
$L_{j+1}/g_{j+1}\le (21/22)L_j/g_j+C'$.
Fix the exponents for $K_j$ and $W_j$ from their real recurrences
first. With those exponents fixed, a bound for $L_j/g_j$ larger
than both $L_0/g_0$ and $22C'$ is preserved at every step.
This gives a uniform exponent for the reciprocal radius.

On $I_{j+1}\subset I_j$, Lemma~\ref{lem:retire} bounds the preceding
wave contributions by $C_0\sqrt{G_j}$ and $4G_j$. The old contributions
are smaller by factors $(G_{j-1}/G_j)^{1/2}$ and $G_{j-1}/G_j$,
respectively, so the constants in \ref{hyp:origin} can be fixed once.
At $t_{j+1}$ the returning wave on the parent has temperature
gradient $-G_{j+1}\nu_{j+1}$ and zero velocity gradient. Adding
the parent gradients and the error in \ref{hyp:accuracy} gives
\eqref{eq:periodic-gradients} for the exact solution. The even cutoff
and odd profile preserve oddness on the zero translation. This closes
the induction and proves Proposition~\ref{prop:step}\ref{item:stage-return}.

\subsection{Effect on the preceding interval}
\begin{proof}[Proof of Proposition~\ref{prop:step}\ref{item:stage-earlier}]
On $[0,t_j]$, \eqref{eq:cutoff-gain} and \eqref{eq:amplitudes} bound
the two leading gradient increments in \eqref{eq:updates} by
$G_{j+1}^C e^{-c/\sqrt{\delta_j}}$ on the support of the new wave.
They vanish off this support. The right-hand side is at most
$N_{j+1}^{-1/8}$ by \eqref{eq:cascade-scales}. Comparison at equal
particle labels adds at most another $N_{j+1}^{-1/8}$ by
\ref{hyp:accuracy}. Formula~\eqref{eq:frequencies} gives
$2N_{j+1}^{-1/8}\le2^{-j-1}$ for every $j$ once $\delta_0$ is
sufficiently small. This is \eqref{eq:periodic-early}.
\end{proof}

\section{Smoothness of the initial data}
We prove Proposition~\ref{prop:step}\ref{item:stage-data} using the initial
velocity selected by the correction with prescribed temperature and endpoints.
Estimate~\eqref{eq:tree} bounds its first angular mean increment by
$N_{j+1}^{-2} R_j N_{j+1}^{o(1)}$. Estimating its $C^r$ norm directly
introduces a further factor $R_j^rN_{j+1}^{o(1)}$. We estimate its dependence on a fixed
number of recent angles before taking derivatives on the physical torus.

\subsection{The transverse Green function}
\begin{lemma}\label{lem:green}
Assume \eqref{eq:budget-traj}. Use the solution with
$(B_1,A_1)(0)=(1,0)$ and put $d:=|k|B_1$ and
$I(t):=\int_0^t d(s)^{-2}\,\rmd s$. For
$(|k|^2 y')'-\beta k_1 y=f$ with $y(0)=y(T)=0$, the Green function is
\[
 G(t,s)=-B_1(t)B_1(s)\frac{I(\min(s,t))[I(T)-I(\max(s,t))]}{I(T)} .
\]
In particular
\[
 |k(0)|^2 y'(0)=-\int_0^TB_1(s)\frac{I(T)-I(s)}{I(T)}f(s)\,\rmd s .
\]
The kernel also satisfies
\[
 |G(t,s)|+|\partial_tG(t,s)|
 \le C\,\frac{d(\min\{s,t\})}{d(\max\{s,t\})} .
\]
On the diagonal take either one-sided derivative. The constant is
polynomial in $1+T+T^{-1}$, $\sup(|k|+|k|^{-1})$, $\sup|d'/d|$
and $\sup|B_1'/B_1|$.
\end{lemma}
\begin{proof}
Putting $y=B_1u$ gives $(d^2u')'=B_1f$. Two integrations with the
endpoint conditions give the formulas. Lemma~\ref{lem:compare} yields
$I(T)-I(s)\le4T/d(s)^2$. Integrating near zero gives
$I(T)^{-1}\lesssim d(0)^2(T^{-1}+\sup|d'/d|)$.
Together with $I(t)/I(T)\le1$ these imply the bound for $G$.
When $t<s$, differentiating $I(t)$ costs the additional bounded factor
$d(0)^2/d(t)^2$ after extracting $d(t)/d(s)$.
When $t>s$, differentiating the tail gives at most
$B_1(s)B_1(t)d(t)^{-2}$. All other terms are bounded by
$|B'_1(t)/B_1(t)|\,|G(t,s)|$.
\end{proof}

Let $d_h(t,\xi)$ be the unit-data amplitude for wave $h$ at the older
labels $\xi$. On $\supp\chi_h$ use the time weight
\[
 w_h(t)=e^{-c/\sqrt{\delta_{h-1}}}
        +\min\{1,d_h(t,0)/d_h(t_h,0)\}.
\]
The early estimate gives $w_h(0)\le 2e^{-c/\sqrt{\delta_{h-1}}}$ for
a common $c>0$. Comparison and localization yield
\[
 w_h(s)\lesssim w_h(t)\quad(s\le t),\qquad
 \frac{d_h(t,\xi)}{d_h(s,\xi)}w_h(s)\lesssim w_h(t)\quad(t\le s).
\]
For $k>h$ we also have $w_k\lesssim w_h$ on the common window.
Use the early bound for wave $k$ up to $t_h$ and
$d_h(t,0)\ge d_h(t_h,0)/2$ thereafter.

For a forcing bounded by $w_h$, split the integral at $s=t$.
Use the first weight inequality for $s\le t$ and the second for
$s\ge t$. Lemma~\ref{lem:green} gives $|y|+|y'|\lesssim w_h$ on the
same support. The equation gives the
bound for $y''$ with an additional factor polynomial in the coefficients
$|k|^{-2}$, $(|k|^2)'$ and $\beta k_1$. For the label derivatives write $p_0=|k|^2$, $b_0=\beta k_1$,
and $L=p_0\partial_t^2+p_0'\partial_t-b_0$. Each
$\partial^\alpha y$ has zero endpoint values and solves
\[
 L\partial^\alpha y=\partial^\alpha f-
 \sum_{0<\eta\le\alpha}\binom{\alpha}{\eta}
 \bigl((\partial^\eta p_0)\partial^{\alpha-\eta}y''
 +(\partial^\eta p_0')\partial^{\alpha-\eta}y'
 -(\partial^\eta b_0)\partial^{\alpha-\eta}y\bigr).
\]
Use the scalar inverse bound for the triple $(y,y',y'')$ with the
time weight $w_h$. By Lemma~\ref{lem:gevrey}\ref{item:gev-positive},
the radius can be reduced so the sum of the three positive-order
coefficient norms is smaller than half the reciprocal of this bound. Summing with the Gevrey weights
and absorbing the commutators gives the same time weight for all three fields.

\subsection{One angular average}
Write $z=z_i$, $n=n_i$, $l=n^\perp$, and let $D$ and $F,\Pi$
refer to the parent. With $D_+=D+N_i n\partial_z$, the leading matrices are
\[
 F_*=F(I+c\psi' l\otimes n),\qquad
 \Pi_*=\Pi+q\psi'\widehat{k}\otimes\widehat{k}.
\]
A leading solenoidal displacement has the form $V=V_0+l w$, with
$D\cdot V_0=0$, $V_0$ independent of $z$, and $\langle w\rangle=0$,
where brackets denote the $z$-average.

\begin{lemma}\label{lem:anglesplit}
Set $W=w+c\psi'(n\cdot V_0)$. The averaged Dirichlet form
\eqref{eq:jacobi-weak} is the parent form on $V_0$ plus the transverse form
\[
 \int_0^T\big\langle |k|^2 W_t^2+\beta k_1 W^2\big\rangle\,\rmd t
\]
along each trajectory.
\end{lemma}
\begin{proof}
Since $Fl=k^\perp$, we have $F_*V=FV_0+k^\perp W$ with
$\langle W\rangle=0$. All cross terms average to zero, as does the
pressure increment because $\widehat{k}\cdot F_*V=(n\cdot V_0)/|k|$
is independent of $z$. Integrate by parts using $W(0)=W(T)=0$ and
$(k^\perp)_{tt}+\Pi k^\perp=-\beta\bfe_2$.
\end{proof}

For a material force $E=F_i^Tf$, substitution of
$w=W-c\psi'(n\cdot V_0)$ gives the forces in the two forms:
\[
 \langle E\rangle-cn\langle\psi'(l\cdot E)\rangle,\qquad
 l\cdot E-\langle l\cdot E\rangle.
\]

\subsection{A finite number of recent angles}
Fix a depth $m$ and consider stages $j-m<i\le j$, with $N=N_{j+1}$.
For fixed derivative order, depth and target accuracy we write $C_j$
for bounds with $\log(2+C_j)\le C(j+3)^C\log G_{j+1}$.
Thus $C_j=N^{o(1)}$ by \eqref{eq:cascade-scales}. Finite products,
a fixed number of independent derivatives, and the embedding of
Lemma~\ref{lem:fibers} at radius $\rho\ge C_j^{-1}$ have this cost.
Constants denoted by $C_j$ may increase from one estimate to the next
within this class. The bounds \eqref{eq:amplitudes} and the slope estimate for $d_i$
bound the constant in Lemma~\ref{lem:green} by $C_j$ on each cutoff support.
Let $P_h$ denote normalized averaging in $z_h$. For a field $f$ at stage
$i$, its $h$-component and its part independent of the retained angles are
\[
 f_h=(I-P_h)P_{h+1}\cdots P_i f,\qquad f_{<}=P_{j-m+1}\cdots P_i f .
\]
An empty product is the identity. Hence $f=f_{<}+\sum_{h=j-m+1}^i f_h$.

For a positive time weight $w$, write
\[
 \|f\|_{\rho;w}=\sum_{n\ge0}\frac{\rho^n}{(n!)^\sigma}
   \max_{|\alpha|=n}\sup_{t,a,z}
           \frac{|\partial_{a,z}^\alpha f(t,a,z)|}{w(t)} .
\]
Write $D_i=\nabla_a+\sum_{h\le i}M_h\partial_{z_h}$.
We say that $E$ has the \emph{component bounds} at level $i$ if,
for every $b>0$ and all sufficiently large $j$, on some radius
$\rho\ge C_j^{-1}$ it decomposes as $E=f+e$ with
\begin{equation}\label{eq:component-bounds}
 \begin{gathered}
 \|e\|_\rho\le N^{-b},\qquad \|f_<\|_\rho\le C_j,\\
 \supp f_h\subset\supp\chi_h,\qquad \|f_h\|_{\rho;w_h}\le C_j
       \quad (j-m<h\le i).
 \end{gathered}
\end{equation}
All representatives are continuous in time with their indicated
spatial derivatives. For a varying endpoint $T$ the radius and the
bounds are uniform over the stated interval of $T$. They may depend
on the fixed depth and accuracy.
A fixed number of products, derivatives on smaller radii or radius
reductions keep $\rho^{-1}$ and the constants within the stated
$C_j$ bound. An unweighted error of every inverse power of $N$
retains that property after multiplication by any fixed power of $N$.

\begin{prop}[Endpoint estimate for the last $m$ phases]\label{prop:resolved}
Let $Y=F_iV$ solve \eqref{eq:jacobi} on stage $i$ with force
$F_i^{-T}E$ and zero endpoint values, so $D_i\cdot V=0$.
If $E$ is continuous in time and has the component bounds at level $i$,
then $V,V_t,V_{tt}$ have the same bounds. The estimates are uniform for
$T\in[t_i,T_{i-1}]$. In particular the $h$-component of $V_t(0)$
is bounded on the same smaller radius by
$2C_je^{-c/\sqrt{\delta_{h-1}}}+N^{-b}$ for every fixed $b$.
\end{prop}

A field supported in $\supp\chi_i$ and bounded by $C_j$ in the
$w_i$ norm can be multiplied by any field at level $i$ of unweighted
norm $C_j$. The average of the product in $z_i$ has the component bounds at level $i-1$.
Indeed, for $h<i$ the projections defining the $h$-component integrate
only variables $z_h,\dots,z_i$. Membership in $\supp\chi_h$ depends
only on the unaffected variables. Nesting of the cutoffs therefore
preserves this support under the projections, and the weighted norm
bound follows from $w_i\lesssim w_h$. The remaining, older component
has unweighted norm $O(C_j)$. Consequently the families with these bounds form an algebra. They are closed under independent differentiation on
a smaller radius, $D/R_{i-1}$ when $D$ is the parent derivative,
and integration from zero since $w_h(s)\lesssim w_h(t)$ for $s\le t$.
For a pure $h$-component the primitive in $z_h$ of mean zero costs
at most $2\pi$ and preserves its support.

\begin{lemma}[Deformation of a periodic wave]\label{lem:resolved-deformation}
Write $R=R_{i-1}$, $\mu=R/N_i$ and $z=z_i$. Suppose the parent
matrices $F,F_t,F^{-1}$ have the component bounds and, at each fixed
order $l$, so do the profiles
$R^{-l}\sigma_l$ and $R^{-l-1}v_l$ of wave $i$. Then
\[
 \frac{F_i-F_*}{\mu},\qquad
 \frac{F_{i,t}-F_{*,t}}{\mu}
\]
have the component bounds on the construction interval $[0,T_{i-1}]$.
\end{lemma}

\begin{proof}
First work with the approximate flow $X^a$ before its Newton
correction. In parent labels its relative velocity is $N_i^{-1}V$.
Set $V_f=n^\perp\partial_z\sigma_0$ and write $V=V_f+\mu H$.
By \eqref{eq:relvel} the coefficient of $\mu^l$ in $H$ is
\[
 n^\perp\partial_z\frac{\sigma_{l+1}}{R^{l+1}}
 +\frac{D^\perp}{R}\frac{\sigma_l}{R^l}
 +F^{-1}\frac{v_l}{R^{l+1}},
\]
where $\sigma_{J_i+1}=0$ and $J_i=J_*+i$ is the truncation order.
Each fixed coefficient has the component bounds. With
$U=U_{2J_i+4}$ at this stage, \eqref{eq:tree} bounds the tail after
order $p$, on half the radius, by
$C_j\sum_{l>p}\mu^l U^{l+2}\le 2C_j\mu^{p+1}U^{p+3}$.
For fixed $p$, $U^{p+3}\le C_j$ by Section~\ref{sec:orders}.
Thus $H$ has the component bounds to arbitrary accuracy.

Let $S_tg$ be the value of a field $g$ at the relative particle
labels at time $t$. The velocity of these labels in the independent
variables is $\mu b(t)$, where
\[
 b=\bigl(V/R,(M_h\cdot V/R)_{h<i},n\cdot H\bigr),\qquad
 L_s g=b(s)\cdot\nabla_{a,z_1,\ldots,z_i}g .
\]
Indeed $n\cdot V_f=0$. The sum of the component norms of $b$ is at
most $C_j$, since $\sum_{h<i}|M_h|/R\le1$. Lemma~\ref{lem:deformation}
bounds composition with this flow on a fixed fraction of the radius.
The smallness it needs holds at every radius $r\ge C_j^{-1}$ used
below since $\mu C_j\to0$.

Freeze $g$ at time $t$. Integration along the relative flow gives
$S_tg=g+\mu\int_0^tS_sL_sg\,\rmd s$. Repeated substitution gives,
at order $k<p$, the term
\begin{equation}\label{eq:phase-pullback}
 \mu^k\!\int_{0<s_k<\cdots<s_1<t}
    L_{s_k}\cdots L_{s_1}g\,\rmd s_k\cdots\rmd s_1 .
\end{equation}
The zeroth term is $g$. The remainder has the same integrand at
$k=p$ with $S_{s_p}$ acting on it. For fixed $p$, allot $r/(2p)$
to each derivative and use the composition bound on a quarter of the
remaining radius. Its unweighted norm is at most $C_j\mu^p\|g\|_r$.
The reciprocal of the final radius is at most $C_j$. In every finite term the derivatives and products are evaluated at the
original labels. Since $w_h(s_k)\lesssim w_h(t)$, these terms inherit
the component bounds of $g$. By taking $p$ large enough
before dividing, $(S_t-I)g/\mu$ has the component bounds.
For a time-dependent $g$ with $g_t$ in the same class, the derivative
of this quotient is
\[
 (S_t-I)g_t/\mu + S_t(L_tg).
\]

Scale the relative displacement by setting $Y:=N_i\Delta a$. Its
leading term is $Y_0:=\int_0^t V_f(s)\,\rmd s=c\psi n^\perp$.
Then $Y_t=S_tV(t)$ before the translation restoring the mean. For $Z=(Y-Y_0)/\mu$ we have
\[
 Z(0)=0,\qquad Z_t=S_tH+(S_t-I)V_f/\mu .
\]
This gives the component bounds for $Z,Z_t,Y,Y_t$.
Use $\bar D=D/R$. The exact chain rule for the approximate flow is
$F^a=(S_tF)(I+\partial_zY\otimes n+\mu\bar D Y)$.
Subtracting $F_*=F(I+\partial_zY_0\otimes n)$ gives
\[
 \frac{F^a-F_*}{\mu}
 =\frac{(S_t-I)F}{\mu}(I+\partial_zY_0\otimes n)
  +(S_tF)(\partial_z Z\otimes n+\bar D Y).
\]
Every factor and its first time derivative now have the component
bounds. The translations restoring the physical means depend only
on time and the fiber parameter. Their $D_i$ derivatives vanish.

To pass to the exact flow, apply $D_i/\mu$ to the material path
estimate \eqref{eq:newton-path-trace} for $q=0,1$. On half the
radius this costs at most $R_i C_j/\mu=N_i^{7/6+o(1)}$.
Since $\log N_i\ge c_m\log N$ and $J_i\to\infty$, the resulting
unweighted error is at most $N^{-b}$ for every fixed $b$ and all
large $j$. This gives both assertions for the exact deformation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:resolved}]
\emph{Induction on the number of phases.}
At level $i$ we prove the component bounds for $F_i,F_{i,t},F_i^{-1}$
and $D_i\theta_{i,0}$ on $[0,T_{i-1}]$, and for the endpoint
inverse on every $[0,T]$ with $T\in[t_i,T_{i-1}]$. At $i=j-m$ there are no retained angles.
The unweighted coefficient bounds on every full construction interval follow from
Proposition~\ref{prop:realize}(b) and $F_t=(\nabla u\circ X)F$.
On a smaller radius the ordinary endpoint inverse at each stage follows from
Lemmas~\ref{lem:coercive}, \ref{lem:gevrey-inverse} and
\ref{lem:fibers}, using $F_{tt}=(\bfe_2\otimes\nabla\theta-\Pi)F$ for
the time derivatives of the mass blocks. The pressure budget holds on
the full construction interval by Section~\ref{sec:orders}.
These estimates cost $C_j$, uniformly for $T\ge t_1$.

Suppose the two conclusions hold at level $i-1$ and put $R=R_{i-1}$.
Construct the means of wave $i$ on its actual interval $[0,T_{i-1}]$.
At each fixed order $l$, \eqref{eq:tree} gives the $w_i$ bound on the newest cutoff for $(\sigma_l,\vartheta_l,Y_l)/R^l$ and
their first time derivatives. In fact their norm with weight
$\epsilon_i B_{1,i}$ is at most $U_l^{l+1}\le C_j$, and on the
cutoff the weight is at most $C_jw_i$ by localization and
\eqref{eq:cutoff-gain}. The profiles vanish outside this cutoff by the oscillatory
coefficient equations with zero data there.

We claim by induction on $l$ that $(v_l,h_l)/R^{l+1}$ and their first
time derivatives have the component bounds at level $i-1$ in parent labels.
Normalize each coefficient of $V$ and $\Theta$ at order $k$ by $R^k$.
Its oscillatory part has the preceding cutoff and weight estimates,
and its mean can only use $v_{k-1}$ or $h_{k-1}$, because the means
enter with an extra $N_i^{-1}$ in \eqref{eq:relvel} and in $\Theta$.
In the two averaged fluxes of Lemma~\ref{lem:expansion}(c), each product
containing an oscillatory factor at total order $l$ satisfies the
averaging estimate just proved. Products involving only means contain
strictly lower mean indices. The multiplier $F_{i-1}$ already satisfies the bounds, and the outer derivative is $D/R$ after dividing
by $R^{l+1}$. Thus the two normalized sources $f_u,f_\theta$, written
in parent labels, have the component bounds. Set
\[
 H(t)=\int_0^t f_\theta(s)\,\rmd s,\qquad
 E=F_{i-1}^T(f_u+H\bfe_2).
\]
Apply the inverse at level $i-1$ to $E$, which is allowed since
$T_{i-1}\in[t_{i-1},T_{i-2}]$. For its displacement $Z$,
\eqref{eq:recover} gives respectively $F_{i-1}Z_t$ and
$H-D_{i-1}\theta_{i-1,0}\cdot Z$ for the normalized means. One
time derivative uses $F_{i-1,t},Z_{tt},f_\theta$ and $Z_t$. This
establishes the claim at order $l$, including $l=0$, where the
mean--mean terms are absent.

\emph{Coefficients of the material equation.}
On $\supp\chi_i$, the leading profile bounds $c_t$ with weight $w_i$.
The amplitude equation bounds $c_{tt}$ and integration bounds $c$ with
the same weight. All three vanish off the cutoff. Hence $F_*,F_{*,t}$
have the component bounds, as do $F_i,F_{i,t}$ by
Lemma~\ref{lem:resolved-deformation}.
The determinant identity gives $F_i^{-1}=\operatorname{adj}F_i$.
Direct differentiation of \eqref{eq:incident} gives
\[
 D_i\theta_{i,0}=D_{i-1}\theta_{i-1,0}
       +\epsilon_i\chi_i\psi'_i n_i
       +\mu\epsilon_i (D/R)\chi_i\,\psi_i .
\]
Both increments have weight $w_i$ on their cutoff, since the incident
amplitude satisfies $\epsilon_i\le C_j w_i(0)\le C_jw_i(t)$.
This closes the coefficient part of the induction before solving the
endpoint problem at level $i$.

Set $\mathcal L_iV=F_i^T((F_iV)_{tt}+\Pi_iF_iV)$ and define
$\mathcal L_*$ by the same formula with $F_*,\Pi_*$. Differentiating
the particle equation in the labels gives
\[
 \mathcal L_iV=F_i^TF_iV_{tt}+2F_i^TF_{i,t}V_t
              +(F_i^T\bfe_2)(D_i\theta_{i,0}\cdot V).
\]
For $\mathcal L_*$ replace $F_i$ by $F_*$ and $D_i\theta_{i,0}$
by $D_{i-1}\theta_{i-1,0}+\psi'B(0)n$. Indeed
$F_*=F+\psi'c k^\perp\otimes n$. With $b=c_t k^\perp$,
\[
 (ck^\perp)_{tt}+\Pi (ck^\perp)=-c\beta\bfe_2+b_t+Mb,
 \qquad b_t+Mb+qk/|k|^2=B\bfe_2 .
\]
Use $B-\beta c=B(0)$ and $(k\otimes k)F_*=k\otimes n$. Hence
each coefficient of $(\mathcal L_i-\mathcal L_*)/\mu$ has the
component bounds, by the differentiated incident temperature and
Lemma~\ref{lem:resolved-deformation}.

\emph{The endpoint inverse.}
Given $E=f+e$ in \eqref{eq:component-bounds}, use $f$ in the split
problem of Lemma~\ref{lem:anglesplit}. The older force
$\langle f\rangle-cn\langle\psi'(l\cdot f)\rangle$ has the
component bounds by averaging. The earlier inverse applies since
$[t_i,T_{i-1}]\subset[t_{i-1},T_{i-2}]$. The transverse force
$l\cdot(f-\langle f\rangle)$ is supported in $\supp\chi_i$ with
weight $w_i$. Lemma~\ref{lem:green} and its weighted derivative
estimate give these bounds for $W,W_t,W_{tt}$. Since
$w=W-c\psi'(n\cdot V_0)$, they also hold for $w,w_t,w_{tt}$.

For $V=V_0+lw$ put $Q:=I-P_i$. Test the split equations first
against $l$ times a scalar with zero angular mean. This makes
$Q(\mathcal L_*V-f)$ parallel to $n$. Testing against a parent
solenoidal field makes $P_i(\mathcal L_*V-f)$ a parent gradient.
Hence $\mathcal L_*V-f=Dp_s+n\partial_z p_f$, where
$\partial_zp_f=|n|^{-2}n\cdot Q(\mathcal L_*V-f)$.
Each surviving term either contains a newest coefficient of
$\mathcal L_*$, one of $w,w_t,w_{tt}$, or
$Qf$. Consequently its $z$-primitive $p_f$ has newest support and
weight. Only the fast pressure enters the residual.
Put $U=V+N_i^{-1}D^\perp\partial_z^{-1}w$.
It has zero endpoints, and $D_i\cdot U=0$ since
$n\cdot D^\perp w=-l\cdot Dw$. Direct substitution gives
\[
 \frac{\mathcal L_iU-D_i(p_s+N_i^{-1}p_f)-f}{\mu}
 =
 \frac{\mathcal L_i-\mathcal L_*}{\mu}U+
 \mathcal L_* (D^\perp/R)\partial_z^{-1}w-(D/R)p_f .
\]
The right side and $U,U_t,U_{tt}$ have the component bounds.
Start with $E_0=E$. At each step choose $E_k=f_k+e_k$ with
$\|e_k\|\le N^{-a}$ and use the preceding construction on $f_k$,
giving $U_k$ and pressure $p_k$. The next force is
$E_{k+1}=(f_k-\mathcal L_iU_k+D_ip_k)/\mu$. It has the component
bounds by the residual identity. The sum
$\sum_{k=0}^{p-1}\mu^kU_k$ has zero endpoint values and is solenoidal.
The remaining force modulo a gradient is exactly
\[
 \sum_{k=0}^{p-1}\mu^k e_k+\mu^p E_p .
\]
At fixed depth $\mu\le N^{-\eta_m}$ for some $\eta_m>0$.
Choose $p\eta_m>b+2$ and $a>b+2$, both independent of $j$.
The unweighted inverse at level $i$ costs $C_j=N^{o(1)}$ on a common
smaller radius. It supplies the remaining displacement and its first
two time derivatives with norms at most $N^{-b}$. The finite sum has
the component bounds on the same interval, which closes the induction.
\end{proof}

\subsection{Summation of the initial data}
\begin{proof}[Proof of Proposition~\ref{prop:step}\ref{item:stage-data}]
Fix an integer $r\ge0$. The temperature increment \eqref{eq:incident}
has $C^r$ norm at most $\epsilon_{j+1}N_{j+1}^{r+o(1)}$. Since
$|n_{j+1}|\gtrsim1$, the early bound in \eqref{eq:cutoff-gain} at time
zero and \eqref{eq:cascade-scales} bound these norms by
$N_{j+1}^{-1}$ for all sufficiently large $j$.

For the velocity write $N:=N_{j+1}$ and choose $m$ with
$r(5/6)^{m+1}<7/6$. On the untranslated fiber the initial increment
is the sum of the means $N^{-2-l}v_l(0)$ and the Newton correction.
The correction has $C^r$ norm at most $N^{r-3-(j+1)/28+o(1)}$ by
Section~\ref{sec:orders}, hence at most $N^{-1}$ for large $j$.

Apply the mean-profile argument in the proof of
Proposition~\ref{prop:resolved} once more, to wave $j+1$ with parent
$j$ and endpoints $0,T_j$. The endpoint inverse needed here is the one
already proved at level $j$. Thus each retained angular component of
$v_l(0)/R_j^{l+1}$ has norm at most
$C_je^{-c/\sqrt{\delta_{h-1}}}+N^{-b}$ for every fixed $b$
and each fixed $l$.

For $j-m<h\le j$ the slowest exponential decay is at $h=j-m+1$.
Since $\delta_{j-m}^{-1/2}/\log N\to\infty$, choosing $b>r+3$
bounds these components by $O(N^{-1})$ after $r$ physical derivatives
for all sufficiently large $j$.

Only frequencies from stages through $j-m$ enter the remaining
component, so each physical derivative costs $R_{j-m}N^{o(1)}$.
For fixed $l$ its contribution to the increment is at most
\[
 N^{-2}R_j(R_j/N)^l R_{j-m}^{\,r}N^{o(1)}
 =N^{-7/6-l/6+r(5/6)^{m+1}+o(1)} .
\]
The exponent at $l=0$ is negative by the choice of $m$.
For the tail, the bound in \eqref{eq:tree} before angular decomposition is
\[
 N^{-2-l+(5/6)(l+1+r)+o(l+r+1)}\le N^{-l/12}
\]
for fixed $r$ and all sufficiently large $j,l$ up to the truncation order. Summing this geometric tail and the finitely many lower orders
bounds the full $C^r$ increment by $O_r(N_{j+1}^{-c_r})$ for some
$c_r>0$. By \eqref{eq:frequencies} this is at most $2^{-j}$ for all
sufficiently large $j$. Absorbing the finitely many earlier increments
in $C_r$ proves the asserted estimate on initial data.
\end{proof}

\subsection*{Data availability}
No datasets were generated or analysed in this work.

\end{document}